\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,array,microtype}
\usepackage[margin=1in,bottom=.87in]{geometry}
\microtypesetup{expansion=false}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{liresult}{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{liexample}[liresult]{Example}
\DeclareMathOperator{\FPdim}{FPdim}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Ad}{Ad}
\renewcommand{\Vec}{\operatorname{Vec}}
\DeclareMathOperator{\disc}{disc}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf1}

\newcommand{\cC}{\mathcal C}
\newcommand{\cS}{\mathcal S}

\newcommand{\cD}{\mathcal D}

\newcommand{\cO}{\mathcal O}
\numberwithin{equation}{section}
\allowdisplaybreaks
\definecolor{ink}{RGB}{13,67,115}
\usepackage[colorlinks=true,allcolors=ink,linktoc=page]{hyperref}
\hypersetup{pdftitle={Grothendieck rings of complex fusion categories: rank 5},
 pdfauthor={Sébastien Palcoux},
 pdfsubject={AI-assisted. Complete human verification is pending.}}
\title[Grothendieck rings of rank 5]{Grothendieck rings of complex fusion categories: rank 5}
\author{S\'ebastien Palcoux}
\address{Beijing Institute of Mathematical Sciences and Applications, Huairou District, Beijing 101408, China}
\email{sebastienpalcoux@gmail.com}
\date{}
\dedicatory{\normalfont\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript. Complete human verification is pending.}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\SU}{\mathrm{SU}}

\newcommand{\SL}{\operatorname{SL}}

\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\usepackage{multicol}
\makeatletter
\newcommand{\compactcontents}{%
  \begingroup
  \small
  \par\medskip\centerline{\normalfont\small\bfseries\contentsname}%
  \setlength{\columnsep}{18pt}%
  \setlength{\multicolsep}{6pt}%
  \renewcommand{\l@section}{\@tocline{1}{0pt}{0pt}{2.2em}{}}%
  \begin{multicols}{2}\@input{\jobname.toc}\end{multicols}%
  \if@filesw
    \newwrite\tf@toc
    \immediate\openout\tf@toc=\jobname.toc\relax
  \fi
  \endgroup
}
\makeatother
\begin{document}
\begin{abstract}
There are seventeen Grothendieck rings of complex fusion categories
of rank five. Every such category has a pseudo-unitary Galois
conjugate, and each ring has a unitary realization.
The sharp bounds for the largest fusion coefficient and the
Frobenius--Perron dimension are $4$ and $48+24\sqrt3$.
We give a proof by hand. The induced unit in the center compares
two character tables. The Galois orbit of the vacuum turns the
second indicator into an estimate on the dimension field. We recover
the fusion rules directly, including the cubic case from a
trace form over $\Q(\zeta_7)^+$.
\end{abstract}
\maketitle
\compactcontents
\subsection*{How the proof works}
First we compare the restrictions of central simples to two
quotients of the sphericalization ring. The ratio of the two
global dimensions is a totally positive algebraic integer, and
certain mixed traces are positive integers. These facts settle
the first cases of descent. For the others we use the rotations
$S$ and $S\Theta^2S$ in the modular representation of the center.
The second operator records the second indicators. Estimating
one linear combination of the two operators preserves information
lost by separate bounds. For the Fourier estimate in rank four
see \cite[\S2.2]{R4}.

After descent the same estimates apply with positive dimensions.
The action of the invertibles reduces the problem to small
multiplication tables and to the case $G=\{\one\}$. In this
last case the degree of $\Q(D)$ controls the number of rows
outside the dimension orbit. Local invariance and the conductor
criterion (Lemmas~\ref{lem:blocks} and~\ref{li:conductor}) restrict
their reductions at primes dividing the codegrees. The restrictions
at three rule out codegree three altogether in this perfect
irrational case (Lemma~\ref{lem:three-block}).
In degree three these restrictions and
the two rotations determine a norm. In degree four a bound
on the index of an order makes a congruence impossible. In
degree five the whole ring is an order and its trace pairing
determines the basis.
\clearpage
\section{The classification}
Let $\cC$ be a fusion category over $\C$. Its rank is the number
of isomorphism classes of simple objects. In its Grothendieck ring
$R=K_0(\cC)$ write $N_{XY}^Z$ for the coefficient of a simple class
$Z$ in $XY$. We classify rings up to isomorphism preserving the
basis of simple classes. Put
\[
 d_X=\FPdim X,\quad D=\sum_X d_X^2,\quad
 \mu=\max_{X,Y,Z} N_{XY}^Z,\quad G=\{X:d_X=1\}.
\]
The group law on $G$ is tensor product. Our terminology follows
\cite{EGNO}. Module categories are finite semisimple.
A spherical structure is a pivotal structure for
which the left and right traces agree. A category is
pseudo-unitary if its intrinsic global dimension equals $D$.

\begin{theorem}\label{thm:five}
Let $\cC$ have rank five.
\begin{enumerate}
\item Some Galois conjugate of $\cC$ is pseudo-unitary.
In particular $\cC$ admits a spherical structure.
\item The seventeen rings in Table~\ref{tab:five} are precisely the
possibilities for $R$. Each has a unitary realization.
\item We have $\mu\le4$ and $D\le48+24\sqrt3$. The two
near-group rings $C_4+4$ and $C_2^2+4$ attain the first bound.
The equivariantization of $C_3+6$ attains the second.
\end{enumerate}
\end{theorem}

A Galois conjugate here means transport of scalars by an automorphism
of $\C$. The positive spherical structure of a pseudo-unitary
category \cite[Proposition~8.23]{ENO} transports back along the
inverse automorphism. The theorem addresses the pivotality question
of \cite[Conjecture~2.8]{ENO} in rank five. Its assertion about
unitarity concerns existence for each ring. Distinct associators
can give the same row.

\begin{table}[ht]
\caption{The seventeen rings. A pair of groups in a row gives one
ring per group. We use $D_{14}$ of order fourteen and the faithful
action of $C_3$ on $C_7$.}\label{tab:five}
\centering\small
\begin{tabular}{@{}crcl@{}}
\toprule
$|G|$&$D$&$\mu$&Realization or fusion rules\\
\midrule
5&5&1&$\Vec_{C_5}$\\
4&8&1&Tambara--Yamagami for $C_4,C_2^2$\\
 &20&3&$\Rep(\operatorname{AGL}(1,5))$\\
 &$16+8\sqrt2$&4&$C_4+4,\ C_2^2+4$\\
\addlinespace
3&21&2&$\Rep(C_7\rtimes C_3)$\\
\addlinespace
2&12&1&$\SU(2)_4$\\
 &12&1&Its modification by the order-two invertible \cite[\S3.5, no.~7]{LPR}\\
 &14&1&$\Rep(D_{14})$\\
 &24&1&$\Rep(S_4)$\\
 &24&1&The twisted $S_4,S_3$ construction \cite[\S3.5, no.~11]{LPR}\\
 &$15+5\sqrt5$&1&$\Ad(\SU(2)_8)$\\
 &$48+24\sqrt3$&3&$C_2$-equivariantization of $C_3+6$ (Example~\ref{li:action})\\
\addlinespace
1&$11/(4\sin^2(\pi/11))$&1&$\Ad(\SU(2)_9)$\\
 &$7(1+2\cos(2\pi/7))^2$&2&$\Ad(\SU(3)_4)$\\
 &60&2&$\Rep(A_5)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Conventions and earlier results}
We use $G+m$ for a near-group ring, with one simple $X$ outside
$G$, fixed by $G$, and $X^2=\sum_{g\in G}g+mX$.
The two non-self-dual modifications in the table are identified
by their numbers in the multiplicity-one list of
Liu, Palcoux and Ren \cite{LPR}. We give constructions in
Section~\ref{sec:models}. For $\SU(n)_k$ we use the unitary
semisimplified quantum-group category at
$q=\exp(\pi i/(n+k))$ \cite{AndersenParadowski,Wenzl}.
The adjoint subcategory $\Ad$ has the weights in the root lattice.
For $\SU(2)_k$ the labels in $i\otimes j$ run from $|i-j|$ to
$\min(i+j,2k-i-j)$ in steps of two.

Alekseyev, Bruns, Dong and Palcoux \cite{ABDP} classified the
integral rings. Schopieray \cite{SchNG} and Meng and Yu \cite{MengYu}
settled the two near-group cases of order four. We indicate how
these families fit the same method. Our proof of sphericality
precedes the recovery of the list. Two features of rank five
are helpful. Every proper fusion subcategory is integral, and
the sphericalization has a commutative Grothendieck ring.

 \section{Two orders in the sphericalization}\label{sec:orders}
Write $\cS\to\cC$ for the sphericalization. Each simple $X$ has
two lifts exchanged by the negative lift $\varepsilon$ of the
unit \cite[\S7.21]{EGNO}. Choose the one with positive dimension
$e_X$. The two dimensions are opposite and their squares equal
the positive squared norm of $X$ \cite[Theorem~2.3]{ENO}.
The choice respects duality. Write
\[
 E=\dim\cC=\sum_X e_X^2,\quad x=1/D,\quad q=1/E,\quad
 K=\Q(D),\quad k=[K:\Q] .
\]
The two quotients at $\varepsilon=1,-1$ are the ordinary order
$R$ and the signed order $T$. Each is free of rank five, with
basis given by the chosen lifts and with character $d$ or $e$.
The signed structure constants are differences of the two lift
multiplicities, whose sums give the ordinary constants.
In particular every conjugate of $e_X$ has modulus at most
$d_X$ by spectral domination.

Write $\tau$ for the unit coefficient on either quotient.
For a simple module $V$ over its complexification, $\Tr_V$
denotes the ordinary matrix trace.

\begin{liresult}[Quotient traces and the sign object {\cite[\S5.7]{LI}}]\label{li:quotient}
The pairing $\tau(ab)$ is perfect, with dual bases $X,X^*$.
The complexified quotient is semisimple and
\[
        \tau=\sum_V \Tr_V/f_V
\]
with algebraic integers $f_V$, the formal codegrees. On viewing $V$
as a module over the sphericalization ring its codegree is $2f_V$.
The negative lift $\varepsilon$ has a central lift $J$ of order
two, of dimension and twist $-1$.
\end{liresult}

\begin{lemma}\label{lem:comm}
Both orders are commutative. In either one the coefficient of the
unit satisfies
\begin{equation}\label{eq:tau}
 \tau(b)=\sum_\chi\frac{\chi(b)}{f_\chi},
 \qquad f_\chi=\sum_X|\chi(X)|^2,\qquad \sum_\chi 1/f_\chi=1 .
\end{equation}
The number of real rows is the number of self-dual simples.
\end{lemma}
\begin{proof}
By Lemma~\ref{li:quotient} either complexified order is
semisimple. Its only possible noncommutative
shape is $\C\oplus M_2(\C)$. The unique scalar character would
be $d$ or $e$ and would have five nonzero integer entries by
Galois invariance. Thus its squared length $a$ would be at least
five. In the trace formula of Lemma~\ref{li:quotient} the
two summands are the scalar character and a two-dimensional trace.
For the scalar character $\chi$ the codegree
is $a$, since $\sum_X\chi(X^*)X$ is $a$ times the corresponding
idempotent. Evaluation at the unit forces the other codegree
to be $2a/(a-1)$, a rational number strictly between two and
three, contrary to integrality.

In the commutative case the rows are mutually orthogonal and
$\chi(X^*)=\overline{\chi(X)}$ by simultaneous unitary diagonalization.
This gives \eqref{eq:tau}. Taking the trace of the linear extension
of duality on the basis and on primitive idempotents proves the count.
\end{proof}

All entries are cyclotomic
integers by \cite[Theorem~8.51]{ENO}, applied to the sphericalization,
whose complexified ring is the product of the two algebras.
The squared length of a row is totally positive. The two distinguished
codegrees are $f_d=D$ and $f_e=E$. Each dimension character and
all its conjugates are real, so their degrees are at most five.

\begin{lemma}\label{lem:index}
In either order the absolute discriminant is the product of the
five codegrees. For a row $\chi$ with field $L$ and codegree $f$,
let $h$ be the index in $\cO_L$ of the image of the order and
$M$ its kernel. With the simple basis orthonormal,
\[
    N_{L/\Q}(f)=|\disc L|\,h^2\det\operatorname{Gram}(M).
\]
\end{lemma}
\begin{proof}
The first assertion follows by taking the squared absolute
determinant of the character table. For the second extend a
basis of $M$ by lifts of a basis of the image. Projecting the
lifts orthogonally off $M$ preserves the full Gram determinant
one. The projected pairing is
$\Tr_{L/\Q}(a\bar b/f)$ by \eqref{eq:tau}, of determinant
$|\disc L|h^2/N_{L/\Q}(f)$. This proves the identity,
also for $M=0$, when we take its determinant to be one.
\end{proof}

\begin{lemma}\label{lem:proper}
Every proper fusion subcategory is integral. Any nontrivial
faithful grading forces $D$ to be an integer.
\end{lemma}
\begin{proof}
A rank-four subcategory acts on a single outside simple, so
its dimensions are multiplicities. A unital subfield of
$R\otimes\Q$ has degree dividing five. This excludes the
Fibonacci ring in rank two and a cubic dimension character in
rank three. In the latter case the character identifies the
rational subalgebra with its cubic field.
For rank two see \cite{OstrikRank2,R2}. In rank three
\cite[Theorem~1.1]{R3} leaves the integral cases and
$C_2+m$ for $m=0,2$ once the cubic field is excluded.

In $C_2+m$ let $P,M$ be the matrices of the involution and the
noninvertible acting on the two exterior simples. These are
symmetric with nonnegative integral entries and $PM=M$,
$M^2=I+P+mM$. If $P$ exchanges the two simples, $M$ is
constant of entry $b$, giving $2b^2=1+mb$, impossible modulo
two. Otherwise $M$ has irreducible characteristic polynomial
$t^2-mt-2$. Its off-diagonal entry has square $2+a(m-a)$
for a diagonal entry $a$, hence two or three, again impossible.
The grading assertion now follows since all components have the
dimension of the neutral subcategory \cite[Proposition~8.20]{ENO}.
\end{proof}

 \section{Central induction and the dimension field}\label{sec:central}
For a spherical fusion category $\cD$ with commutative ring,
let $F:Z(\cD)\to\cD$ be the forgetful functor and $I$ its
right adjoint. The center is modular \cite[Theorem~1.2]{MugerCenter}.
Use the symmetric modular matrix $S$ obtained by dualizing one
label in the trace of double braiding, normalized by $\dim\cD$.
Write $\Theta$ for the diagonal twist. The labels are central
simples, including the unit $\one$, also called the vacuum.

\begin{liresult}[Induction labels {\cite[Proposition~2.4, Theorems~2.5
and~2.13, Example~2.9]{OstrikRank3}, \cite[(5.1)]{LI}}]\label{li:induction}
The character rows of
$K_0(\cD)$ index distinct simples $A_\chi$ in the center, labeled
so that, with codegrees $f$ in this ring,
\begin{equation}\label{eq:induct}
 \begin{gathered}
 FI(X)=\bigoplus_U UXU^*,\qquad I(\one)=\bigoplus_\chi A_\chi,\\
 \theta_{A_\chi}=1,\qquad \dim A_\chi=\dim\cD/f_\chi,
 \qquad S_{A_\chi,Y}=\chi(FY)/f_\chi .
 \end{gathered}
\end{equation}
\end{liresult}

Thus the modular character of $A_\chi$ in our convention is
$Y\mapsto\chi(FY)$. Using the undualized double braiding instead
exchanges the indexing labels $A_\chi$ and $A_{\bar\chi}$.
The sum of the induction labels, viewed as coordinate vectors,
is fixed by $S$ as well as by $\Theta$. Indeed its image has
$Y$-coordinate $\tau(FY)$ by \eqref{eq:tau}, which is $[I(\one):Y]$.

\subsection{The two sectors}
In $\cD=\cS$, Lemma~\ref{li:quotient} gives the codegrees
$2f_\chi$ in \eqref{eq:induct},
where henceforth $f_\chi$ is taken in the corresponding quotient.
In particular $A_e=\one$ and
\begin{equation}\label{eq:up}
 \dim A_\chi=E/f_\chi,\qquad
 S_{A_\chi,Y}=\chi(FY)/(2f_\chi).
\end{equation}
For the central lift $J$ of Lemma~\ref{li:quotient},
$I(\varepsilon)=JI(\one)$ is disjoint from $I(\one)$ by
dimension signs. Hence the unit coefficient of $FA_\chi$
is one in both quotients.

The ratios $\kappa_Y=S_{J,Y}/S_{\one,Y}$ are signs by the modular
character formula. An arbitrary label is called ordinary or
signed according as $\kappa_Y$ is $+1$ or $-1$. The scalar of
the double braiding with $J=J^*$ is $-\kappa_Y$ since
$\dim J=-1$. Thus $\theta_J=-1$ cancels this sign in balancing,
and we have
\begin{equation}\label{eq:kappa}
 \kappa_{A_\chi}=\chi(\varepsilon),\quad
 \kappa_{JY}=\kappa_Y,\quad
 S_{JY,W}=\kappa_W S_{Y,W},\quad
 \theta_{JY}=\kappa_Y\theta_Y .
\end{equation}

A sign grading assigns signs to the simples of $\cC$ so that
the sign of each summand of a product is the product of the
two signs. We call the signed rows outside the Galois orbit of $e$
\emph{complementary}.

\begin{lemma}[Columns and descent {\cite[Propositions~5.19--5.20 and their proofs]{LI}}]\label{lem:columns}
For a cyclotomic automorphism $g$ put $P_g=A_{ge}$, $U_g=FP_g$
and $V=FA_d$. For either type of row
\begin{equation}\label{eq:uv}
 \chi(U_g)=f_\chi/g(f_\chi),\qquad
 \chi(V)=f_\chi\,d(FA_\chi)/D>0 .
\end{equation}
All codegrees lie in $K$, a totally real abelian field.
Each is a $d$-number, meaning that all its conjugates are associates.
The ratio $\alpha=E/D$ is a totally positive algebraic integer,
least at the given embedding.
The fields $\Q(d),\Q(e)$ generated by the two dimension
characters contain $K$ and their Galois groups over $K$ embed
in the group of sign gradings. If all complementary codegrees
are rational and either $k\le3$ or $D$ is a unit at a place
above two, some Galois conjugate of $\cC$ is pseudo-unitary.
\end{lemma}

If $D$ is irrational, Lemma~\ref{lem:proper} excludes nontrivial
sign gradings. Thus $\Q(d)=\Q(e)=K$ by Lemma~\ref{lem:columns}.

The $d$-number property implies $N_K(D)\mid(\Tr_K D)^k$,
since $\Tr_K(D)/D$ is integral. At any prime the valuations
of all conjugates of a $d$-number coincide. The sum of squared
lengths on the orbit of $d$ is $[\Q(d):K]\Tr_K D$, since each
embedding of $K$ has that many extensions to $\Q(d)$. When both
dimension characters have field $K$, the factor is one and the
same statements apply to $e$ and $E$.

If $D$ is rational, it is an integer, and $\cC$ is already
pseudo-unitary \cite[Propositions~8.23--8.24]{ENO}. We call this
case \emph{weakly integral}. For descent in the other cases
replace $\cC$ by a Galois conjugate maximizing $E$ and take
positive lifts anew. The fusion rules and $D$ are unchanged.
Once $E=D$ we may use \eqref{eq:induct} directly in the
positive spherical conjugate, with $A_d=\one$, $P_g=A_{gd}$.
Then $D/f_\chi$ is an algebraic integer, and symmetry of $S$
in Lemma~\ref{li:induction} gives
$\chi(FP_g)/f_\chi=S_{A_\chi,P_g}=g(d(FA_\chi)/D)=1/g(f_\chi)$.

 \section{Rotation and reduction at a prime}\label{sec:local}
Until further notice $\cD$ is any spherical fusion category with commutative
ring. Use the full codegrees of $\cD$ in \eqref{eq:induct}.
Let $N$ be the order of $\Theta$. The center gives a unitary
representation of $\SL_2(\Z/N)$ with standard generators
\[
 S=\rho\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 \Theta=\rho\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 S\Theta S=\Theta^{-1}S\Theta^{-1}
\]
by \cite[Proposition~2.12]{ENO} and
\cite[Theorem~6.7]{NgCong}. This is unitarity of the numerical
matrices and requires no positivity assumption on the dimensions.
For a unit $a$ modulo $N$ let $H(a)$ denote the action of
$\operatorname{diag}(a,a^{-1})$ and put
$\sigma_a(\zeta_N)=\zeta_N^a$. By
\cite[(4-4), Theorem~II and Remark~4.5]{DLN}, $S$ has entries in
$\Q(\zeta_N)$ and
\begin{equation}\label{eq:galois}
 \sigma_a(S)=H(a)S=SH(a)^{-1},\qquad
 H(a)A_\chi=A_{\sigma_a^{-1}\chi}.
\end{equation}
The last equality follows by conjugating the entire column in
\eqref{eq:induct}. In the sphericalization it holds also for the
$J$-translates, by \eqref{eq:kappa}. We extend $\sigma_a$ when
needed. The permutation so obtained is independent of the extension.

\subsection{Indicators}
Let $\nu_n^Y(X)$ be the trace of the rotation on
$\Hom(FY,X^{\otimes n})$. Form the class
$\nu_n^Y=\sum_X\nu_n^Y(X)X$. Write $\nu_n$ for the class at
the vacuum and abbreviate $\nu=\nu_2$, $\nu_X=\nu_2(X)$.
For a simple $Y$ of the center the $n$th power of this rotation is
$\theta_Y^{-1}$, and the traces of all its powers lie in
$\Q(\zeta_N)$ \cite[Lemmas~2.5, 2.7 and Proposition~5.7]{NgCong}.

\begin{liresult}[Inserted indicators {\cite[proof of Theorem~5.1 and (5.13)]{LI}}]\label{li:insert}
With $I(X)$ denoting its multiplicity vector, for $n\ge1$ one has
\begin{equation}\label{eq:insert}
 \nu_n^Y(X)=(S\Theta^n I(X))_Y,\qquad
 \nu_n^Y=\sum_W S_{Y,W}\theta_W^n [FW],\qquad
 (S\Theta^n S)_{Y,A_\chi}=\chi(\nu_n^Y)/f_\chi .
\end{equation}
\end{liresult}

Charge conjugation commutes with $S,\Theta$ and takes $I(X)$ to
$I(X^*)$. Thus Lemma~\ref{li:insert} gives $\nu_n^{Y^*}(X^*)=\nu_n^Y(X)$, with no complex
conjugation on the right. In particular the twist trace on $I(X)$ is
$\dim\cD\,\nu_n(X)$ for the $n$th power. On simple objects
$\nu_1(X)=[X:\one]$ and $\nu_X$ vanishes off the self-duals,
where it is a sign.

\begin{lemma}\label{lem:sign}
If a self-dual simple $X$ occurs with odd multiplicity in $WW^*$
then $\nu_X=1$.
\end{lemma}
\begin{proof}
With $j$ the pivotal structure, the self-duality $j_W\otimes1_{W^*}$
of $WW^*$ is symmetric since $j_W^*j_{W^*}=1$.
If the self-duality on $X$ were skew, the induced nondegenerate
form on its multiplicity space would be alternating, impossible
in odd dimension.
\end{proof}

\subsection{Blocks and columns}
Fix a place above $p$ in a cyclotomic splitting field. A block $B$
consists of all rows with a given reduction. In the commutative
case its decomposition column is $h_B=\sum_{\chi\in B}A_\chi$
in the central basis. The local factor at $p$ is the subgroup of
$\SL_2(\Z/N)$ congruent to the identity modulo the prime-to-$p$
part of $N$.

\begin{lemma}[Block columns {\cite[Theorems~5.11, 5.15 and (5.12)]{LI}}]\label{lem:blocks}
The local factor at $p$ fixes $h_B$, and $S h_B$ is supported
on twists of order prime to $p$. If the absolute norm of the
full codegree $f_\rho$ is a power of $p$, then
\[
       \sum_{\chi\in B} S_{A_\rho,A_\chi}=[\rho\in B].
\]
At two, common lifts identify the two quotient orders modulo
two. For each residue character, the ordinary and signed rows
reducing to it have equal sums of reciprocal quotient codegrees.
Reduction matches the dyadic-unit codegrees individually.
\end{lemma}

In either quotient, group the rows into orbits under inertia,
the subgroup acting trivially on the residue field. Over the
maximal unramified subfield of the local splitting field, each orbit
corresponds to a totally ramified field factor. Let $\mathcal O$
be the product of their integer rings. For the order $A$ after
this unramified extension, its conductor is the largest ideal
of $\mathcal O$ contained in $A$.

\begin{liresult}[Conductor criterion {\cite[Proposition~6.1 and Lemma~6.2 with its proof]{LI}}]\label{li:conductor}
Normalize $v(p)=1$. For an inertia orbit of size $e$ and
codegree $f$, the conductor in the corresponding factor is
$f\mathfrak D^{-1}$, where $\mathfrak D^{-1}$ is the lattice
dual to its integer ring for the field trace. The conductor
exponent is $ev(f)-d'$, with $d'$ the different exponent,
equal to $e-1$ if $p\nmid e$. At exponent zero the orbit is
the whole block. At exponent one the block contains exactly
one other inertia orbit, also of exponent one.
\end{liresult}

In particular an unramified row with $v(f)=1$ has just one
partner orbit. For a rational row this partner is stable
under Frobenius, which acts on the residue field by $p$th powers.

\begin{lemma}[Prime support and coprime rotations {\cite[Corollary~5.12 and Proposition~5.13]{LI}}]\label{lem:coprime}
Use the full codegree $f_\chi$ of $\cD$.
The primes occurring in twist orders on the support of the
$A_\chi$ column of $S$ are precisely those dividing the norm
of $f_\chi$. If $n$ is coprime to that norm, take a unit $l$
modulo $N$ congruent to $n$ on the prime powers of $N$
supported on this norm. At any twist-one label $P$,
\begin{equation}\label{eq:coprime}
 (S\Theta^n S)_{P,A_\chi}=\sigma_l^{-1}(S_{P,A_\chi}),
 \qquad \chi(\nu_n)/f_\chi=\sigma_l^{-1}(1/f_\chi).
\end{equation}
In particular $\chi(\nu)=1$ for an odd rational codegree.
\end{lemma}

 \section{Two estimates on the same representation}\label{sec:rotation}
We now use $\cD=\cS$ before descent and $\cD=\cC$ in a
positive conjugate after descent. In either case assume that
the dimension characters have field $K$. Let
$\Gamma=\Gal(K/\Q)$, of order $k$. A character
$\eta$ of $\Gamma$ has Dirichlet conductor $c$ through
\eqref{eq:galois}, since $K$ lies in the cyclotomic field of
the representation by the vacuum entry at $A_d$. Set
\[
 \widehat a=\sum_{g\in\Gamma}\eta(g)g(a),\qquad
 P_R=\frac1k\sum_{\chi\text{ ordinary}}|\widehat{1/f_\chi}|^2 .
\]
Define $P_T$ similarly on signed rows. The orbit of $d$ alone
contributes $|\widehat x|^2$ to $P_R$, and that of $e$ contributes
$|\widehat q|^2$ to $P_T$. For background on Dirichlet characters,
conductors and the conductor--discriminant formula used below,
see \cite{Washington}.

\subsection{The projection}
In the positive model put $b_\chi=\chi(\nu)/f_\chi$ and
$y=b_d=d(\nu)/D$. Before descent the following rule specifies
the signed version. Use one lift $\widetilde X$ of each simple
and denote its class in $T$ by $[\widetilde X]_-$.

\begin{liresult}[Second indicators {\cite[Corollary~5.16 and its proof]{LI}}]\label{li:signed}
In the sphericalization the two lifts of each self-dual simple
have opposite second indicators. The class
\[
 z=\sum_X\nu_2(\widetilde X)[\widetilde X]_-
\]
is independent of the choices. The full indicator class maps to
$2z$ in the signed quotient and to zero in the ordinary quotient.
\end{liresult}

Thus $z$ is the signed class of the sum of lifts with positive
indicator. Put $b_\chi=\chi(z)/f_\chi$ on signed rows and
$y=b_e=e(z)/E$. For $l,m\in\C$ set
\[
 H_\eta(l,m)=\frac1{\sqrt c}
 \begin{cases}
 \max\{|l+\eta(2)m|,|-l/2+\eta(2)m|,|m|\},&c\text{ odd},\\
 \max\{|l|,2|m|\},&c\text{ even}.
 \end{cases}
\]
Here $\eta(2)$ uses the primitive character modulo $c$.
At the trivial character take $c=1$ and $\eta(2)=1$.
The next result extends the dimension-block estimate of
\cite[Lemma~4.1]{SchopierayBlock} to both orders.

\begin{lemma}[Joint Fourier bounds {\cite[Theorem~6.20, (6.19)--(6.20) and proof]{LI}}]\label{lem:projection}
The $b_\chi$ belong to $K$ and transform equivariantly under
Galois conjugation of $\chi$. In the positive model,
\[
 \frac1k\sum_{\chi\text{ ordinary}}
   |l\widehat{1/f_\chi}+m\widehat{b_\chi}|^2\le H_\eta(l,m)^2,
 \qquad cP_R\le1 .
\]
In the sphericalization,
\[
 \frac{|l|^2}2 P_R+\frac1k\sum_{\chi\text{ signed}}
   |\tfrac l2\widehat{1/f_\chi}+m\widehat{b_\chi}|^2\le H_\eta(l,m)^2,
\]
\[
 c(2P_R+P_T)\le4,\qquad
 c\max(P_R,P_T)\le\gcd(c,4),\qquad
 \sqrt c\,|\widehat q|+cP_R\le2.
\]
\end{lemma}

\subsection{Restriction to the dimension orbit}
\begin{lemma}\label{lem:rotation}
For complex $l,m$ we have $|l\widehat x+m\widehat y|\le H_\eta(l,m)$
in a positive model, and $|l\widehat q/2+m\widehat y|\le H_\eta(l,m)$
in the sphericalization.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:projection} retain the $k$ rows of the
dimension orbit. Their summands have equal modulus since
$\widehat{g(a)}=\eta(g)^{-1}\widehat a$.
\end{proof}

\paragraph{Checking the phase at conductor seven.}
Consider $\Ad(\SU(3)_4)$ with the products in Section~\ref{sec:cubic}.
The self-duals $\one,Y,Z$ have indicator one by Lemma~\ref{lem:sign},
using $Z^2$ and $XX^*$. Write $\zeta=\exp(2\pi i/7)$,
$t_j=\zeta^j+\zeta^{-j}$ and $t=t_1$. The dimensions of $Y,Z$
are $t(t+1),t(t+2)$. Using $t^3+t^2-2t-1=0$ gives
\[
  7x=(1+t)^{-2}=2+t_3,\qquad
  7y=(1+2t)/(1+t)=2+t_2 .
\]
Thus $y=\sigma_2^{-1}(x)$ and $\widehat y=\eta(2)\widehat x$.
For either nontrivial $\eta$, the Gauss sum gives
$\sqrt7\,|\widehat x|=1$. Replacing $\eta(2)$ by its inverse
in $H_\eta$ would give $\sqrt3\le3/2$ on taking
$l=-\eta(2)^{-1}$ and $m=1$.

\subsection{The constant coefficient}
Write $s=\Tr_K x$, $t=\Tr_K q$ and $Q=\Tr_K y$.
In a positive model put $t=s$.
The following estimate is effective when the dimension orbit accounts
for most of the rank.

\begin{liresult}[Constant coefficient {\cite[Proposition~6.22]{LI}}]\label{li:constant}
In rank five we have
\begin{equation}\label{eq:constant}
       1\ge Q\ge 2|t-k/5|+2k/5-1 .
\end{equation}
\end{liresult}

\begin{lemma}\label{lem:constant}
In the positive case, for any collection of rational character
rows outside the dimension orbit,
\[
                   Q^2+k\sum_\chi|\chi(\nu)/f_\chi|^2\le1 .
\]
For every rational row we have $\chi(\nu)\equiv f_\chi\bmod2$
in the positive case. In the signed quotient of the sphericalization
the corresponding statement is $\chi(z)\equiv f_\chi\bmod2$.
\end{lemma}
\begin{proof}
For the squared norm bound use Lemma~\ref{lem:projection}
with trivial character and $(l,m)=(0,1)$. The $k$ dimension
rows contribute $Q^2$ in total. Each specified rational row
contributes $k|\chi(\nu)/f_\chi|^2$.

For parity, the two entries in a dual pair are
equal integers and contribute evenly to the squared length.
On a self-dual column the coefficient of $\nu$ in the positive
case or of $z$ in the signed quotient is a sign, by
Lemma~\ref{li:signed} in the latter case. The congruence
then follows from $n^2\equiv\pm n\bmod2$.
\end{proof}

 \section{Descent of sphericality}\label{sec:descent}
We prove the first part of Theorem~\ref{thm:five}. Take $D$
irrational, maximize $E$ as in Section~\ref{sec:central},
and retain $s,t,\alpha=E/D$.
In the signed quotient the classes $V=FA_d$ and $U_g=FA_{ge}$
have unit coefficient one. Each $U_g$ is a unit of the order,
since its regular determinant is one by \eqref{eq:uv}.
The contribution of the $e$-orbit to $\tau(V)$ is
$\Tr_K(q\alpha)=s$.

\subsection{Rational complementary codegrees in degrees two and three}
By Lemma~\ref{lem:columns}, for $k=2,3$ a positive
conjugate exists whenever the signed codegrees outside the
dimension orbit are rational. This is automatic at $k=3$,
since the two remaining codegrees belong to $K$ and have
degree at most two.

\subsection{The remaining quadratic pair}\label{sec:desc-quad}
Suppose $k=2$ and some complementary signed codegree is irrational.
It belongs to $K$ and its row has degree at most three, so the signed
character algebra is $K\times K\times\Q$. Write $E,E'$ and $H,H'$
for the two codegree pairs, $E\ge E'$ and $H>H'$, and $g$ for the
rational row's codegree. Primes denote conjugation.
We first record a small exclusion also needed in degree four.

\begin{lemma}\label{lem:desc-two}
Here $g\ge3$. When $k=4$ neither remaining codegree is two.
\end{lemma}
\begin{proof}
Suppose the rational row has codegree two, with induction label $A$.
Then $b_Y=4S_{A,Y}$ is the integer obtained by evaluating
this row on $FY$. On the induction labels in each quotient
the entries $b$ sum to two by the unit coefficient of $FA$.
The $k$ signed dimension entries are one, by Galois conjugation from
the vacuum, and the $k$ ordinary dimension entries are equal positive
integers by symmetry and Perron positivity. These labels and
their $J$-translates are disjoint, with equal squared entries on
each pair. At $k=4$ these eight entries and their translates
exhaust $\sum b_Y^2=16$, forcing each quotient sum to be four,
a contradiction. At $k=2$ the four dimension entries are one.

Now $A$ is signed. The three remaining signed entries have the form
$a,a,-2a$, so vanish by the squared norm. In particular $b_A=0$.
Use the two sectors distinguished by $S_{J,Y}/S_{\one,Y}=\pm1$,
called ordinary and signed respectively. The squared masses are
eight in each, by orthogonality against the $JA$ row.
Twists agree on ordinary $J$-pairs and are opposite on signed pairs.
By $S\Theta S=\Theta^{-1}S\Theta^{-1}$ we have $\sum b_Y^2\theta_Y=4b_A=0$.
The ordinary dimension entries and their translates give four at
twist one. Thus the remaining ordinary mass is at twist $-1$.
Next $b_Y S_{\one,Y}$ sums to zero in each sector by orthogonality
against $\one,J$. It is constant on $J$-pairs and sums to $s$ on
the four known ordinary positions. Hence
\[
 1=4S_{A,\one}=\sum_Y b_Y S_{\one,Y}\theta_Y=2s .
\]
But in the signed unit trace of $V=FA_d$ the dimension pair
contributes $s$, the rational row $b_{A_d}/2=1/2$, and the other
pair a strictly positive amount.
\end{proof}

Suppose $E<D$. Put $c=\disc K$, $\delta=q'-q$, $\Delta=x'-x$.
Since $\alpha=E/D$ is a totally positive algebraic integer below one,
$A=\Tr\alpha\ge3$, $\alpha'-\alpha\ge\sqrt c$. Thus
\[
 2s=tA+\delta(\alpha'-\alpha)>2t,\qquad
 2\Delta=t(\alpha'-\alpha)+\delta A.
\]
Write $W=1-1/g-t=\Tr(1/H)$, $u=H/H'$, $n=u+1/u$ and
$\lambda=(n-2)/(n+2)$. The signed unit trace of $V$ gives
\[
 1=s+\gamma/g+\Tr(\xi/H),\qquad
 0<\Tr\big(\xi/(1+u)\big)=\Tr(\xi/H)/W<1 ,
\]
where $\gamma$ and $\xi$ are its evaluations at the rational row
and the $H$-row. They are totally positive algebraic integers,
with $\gamma$ rational. The unit $u$ has integral trace $n$. If $n+2\mid c$,
then $y=\sqrt c\,\xi/(1+u)$ is integral since
$c/(1+u)^2=c/(u(n+2))$. This would make the trace above equal to
the integer $(y-y')/\sqrt c$. Thus $n\ge7$, as $n=3,4,5,6$
give $c=5,12,21,8$ respectively.

By Lemma~\ref{lem:projection},
\begin{equation}\label{eq:descquad}
 \frac4c\ge 2\Delta^2+\delta^2+\lambda W^2
 \ge ct^2/2+\lambda W^2
 \ge\frac{c\lambda}{c+2\lambda}(1-1/g)^2,\qquad
 \max(\Delta^2,\delta^2+\lambda W^2)\le\frac{\gcd(c,4)}c .
\end{equation}
Here $\lambda W^2=(1/H-1/H')^2$.
Since $g\ge3$ and $\lambda\ge5/9$, $c\ge21$ is impossible.
At $c=13,17$ the second bound gives $t\le2/c$ and
$(5/9)(2/3-2/c)^2\le1/c$, also impossible.

We use three elementary restrictions at $c=5,8,12$.
First $gN(E)N(H)$ is a square by the order discriminant.
Thus $g$ is a rational norm from $K$. This excludes three
by inertness for $5,8$, and for $12$ by reducing
$a^2-3b^2=3m^2$ with coprime integer coordinates modulo three.
Indeed $3\mid a$ and then $3\mid b^2+m^2$, a contradiction.
Thus $g\ge4$, and at $c=8$ we also have $g\ne5$ by inertness.
Secondly $g,H$ divide $E$ by induction.
Finally $c$ divides $\Tr(E)$ and $\Tr(H)$ by the squared distance
between conjugate rows. Indeed this distance is the sum of their
codegrees by orthogonality, and every entry difference belongs
to $\sqrt c\,\Z$. The possibilities for $n$ follow from
$n^2-4=cj^2$ for some $j\in\Z$. Equivalently $u$ is a positive
power of the least totally positive unit above one. Divide by
powers of that unit to see this. Its trace is $3,6,4$ for
$c=5,8,12$ respectively.

\emph{Discriminant twelve.}
Here $n\ge14$, so $\lambda\ge3/4$. The last lower bound in
\eqref{eq:descquad} is at least $3/8>4/c$.

\emph{Discriminant five.}
Here $t\le2/5$. At $n=7$ write $H=M(3+\sqrt5)/2$ with $M$
a positive integer, since the quotient is rational and integral.
Then $5\mid M$ and $W=3/M\ge3/4-2/5$, forcing $M=5$.
Now $\lambda W^2=1/5$ forces $\delta=0$, so $E$ is integral and
$E=10g/(2g-5)$. As $g\mid E$ we get $g=5,E=10$.
Thus $s$ is a multiple of $1/5$ by the signed trace of $V$,
and $s\le2/5$ by $\Tr(\xi/H)\ge2/5$.
Since $A\ge3$ this gives $A=10s=4$, impossible since an irrational
algebraic integer of trace four in this field cannot be totally positive.

Otherwise $n\ge18$, $\lambda\ge4/5$ and $W\le1/2$, so $t\ge1/4$.
If $E$ is irrational then the unit $E/E'$ gives
$\delta\ge t/\sqrt5$. Thus $2/\sqrt5\ge2\Delta\ge8t/\sqrt5$,
forcing $t=1/4$ and $W\ge1/2$, contrary to
$\delta^2+\lambda W^2\le1/5$. Hence $E$ is rational.
Since $5\mid2E$ and $E=2/t\le8$ we get $E=5$.
This contradicts $n+2=N(H)W^2\le25/4$.

\emph{Discriminant eight.}
Here $n\ge34$, $\lambda\ge8/9$, so \eqref{eq:descquad} excludes
$g\ge6$. Thus $g=4$. If $n=34$ write $H=M(3+2\sqrt2)$
as before. Then $4\mid M$ and $6/M=W<3/4$, so $M\ge12$
and $t\ge1/4$. Rational $E$ is impossible since $M\mid E$
and $E=2/t\le8$. For irrational $E$ one has
$\delta\ge t/\sqrt2$ and $A\ge4$, whence $\Delta\ge\sqrt8\,t$,
contradicting $2\Delta^2\le1/2$.

Otherwise $n\ge198$ and $\lambda\ge49/50$.
At irrational $E$ the same estimate gives
$2\Delta^2+\lambda W^2\ge16t^2+(49/50)(3/4-t)^2>1/2$.
At rational $E$ the integer $N(H)$ is a square by the discriminant.
So $n+2$ is a square, giving $n+2\ge34^2$ since
$u$ is a power of $3+2\sqrt2$ and only even powers give squares.
Indeed $n+2=(\sqrt u+1/\sqrt u)^2$ and the square root is a
nonzero integral multiple of $\sqrt2$ for odd powers.
Thus $EW\ge34$ and $E\ge48$, so $\lambda W^2\ge
(1-4/34^2)(17/24)^2=1/2$, again impossible.
This proves descent in quadratic degree.

 \subsection{Quartic descent}\label{sec:desc-quartic}
The following restriction applies before choosing any spherical
structure on $\cC$.

\begin{liresult}[Codegree three {\cite[Theorem~6.13]{LI}}]\label{li:three}
Suppose $\rank\cC=5$ and $D$ is irrational. If either quotient
order has a character of codegree three, then $K$ is quadratic
and three splits or ramifies in $K$. In each order there is a
unique such character, and it is rational.
\end{liresult}

Now suppose $k=4$. Then each algebra is $K\times\Q$ and all simples are self-dual.
Let $f,g$ be the ordinary and signed rational codegrees, so
$s=1-1/f$, $t=1-1/g$. In the signed algebra the class $V=FA_d$
is $(\alpha,r)$ with $r=g/f$ by its unit coefficient.
In particular $f\mid g$. Lemma~\ref{lem:desc-two} excludes $f=2$.
Codegree three would force $k=2$ by Lemma~\ref{li:three}.
Hence $g\ge f\ge4$.

Suppose $E<D$. The four conjugates of $\alpha$ are distinct.
Indeed if $i\ne1$ fixes $\alpha$, then $FA_{ie}$ has dimension
$E/i(E)=D/i(D)>1$ equal to its Perron dimension. Thus some
nonunit simple has a lift attaining the Perron bound. The positive
lifts attaining it are closed under products and duals by the triangle
inequality. A proper subcategory so obtained is integral by
Lemma~\ref{lem:proper}. Since the Perron map has one-dimensional
kernel, this would force rank two, hence a nonunit invertible $h$.
Such an $h$ fixes every exterior simple, as the kernel is spanned by
$1-h$. The resulting row $1,-1,0,0,0$ has the excluded codegree
two. Thus all lifts of
positive dimension attain the bound, contrary to $E<D$.

\subsubsection*{Four traces}
Write $G=\operatorname{Gal}(K/\Q)$ additively, with $0$ indexing
the minima of $q_i,\alpha_i$. Put $A=\Tr_K\alpha>4$.
All $(\alpha_i,r)$ lie in the signed order. Indeed the induction
class for the ordinary conjugate $i(d)$ has field value $E/i(D)$
and rational value $r$ by the unit coefficient. Divide by the
induction unit $(E/i(E),1)$. Thus
\begin{equation}\label{eq:desc-traces}
 n_j=\sum_i q_i\alpha_{i+j}-s\in\Z_{\ge0},\qquad
 n_0=0,\qquad L=\sum_j n_j=tA-4s>0 .
\end{equation}
The unit coefficient before subtracting one is positive.
In particular $q$ cannot be rational, for then $s=tA/4>t$.
For any integral polynomial in the four conjugates whose value
is rational, that value is congruent modulo $g$ to the polynomial
at $r,r,r,r$. Indeed the rational axis intersects the order in
$g\Z$ by the rational primitive idempotent. For a quadratic
character $\eta$ put $W=|\widehat\alpha(\eta)|$.
Using also the product of the sums on its two cosets, we obtain
\begin{equation}\label{eq:desc-cong}
 A\equiv4r\bmod g,\qquad
 W^2\equiv A^2-16r^2\bmod{4g},\qquad
 H=N(\alpha)\equiv r^4\bmod g,\qquad
 H<\left(\frac{A^2-W^2}{16}\right)^2 .
\end{equation}
The last bound uses strict AM--GM on each pair.
If $W\ne0$ then $W=m\sqrt d$ for an integer $m>0$, since the
Fourier sum is a trace-zero algebraic integer in the quadratic
field of $\eta$. Here $d$ denotes its squarefree radicand.
Also, any odd prime with odd valuation in $f$ or $g$ must be
totally ramified in $K$. Otherwise its inertia has order at most
two, so its exponents in $\disc K$, $N(D)$ and $N(E)$ are even
by tame ramification and the $d$-number property. Now compare
order discriminants. Total ramification at an odd prime requires
a cyclic quartic field and a prime $1\bmod4$ dividing the
quadratic radicand.

\subsubsection*{Pair masses}
For any two positions write $v$ for the sum of their $q_i$.
We claim
\begin{equation}\label{eq:desc-pair}
       |t-2v|\le B,\qquad
       B=\begin{cases}0.654&g=4,\\1/\sqrt2&g>4.\end{cases}
\end{equation}
For an involution pair the deviation is a quadratic Fourier magnitude,
at most $1/\sqrt d$ by Lemma~\ref{lem:projection}.
In a cyclic field the other pairs have deviation bounded by
$\sqrt2$ times the faithful magnitude, adding its real and imaginary
parts. A faithful character has conductor at least fifteen,
and if even at least sixteen, since $8\mid\varphi(c)$.
This proves the general bound, and the stronger one except
possibly at even conductor.

Let $g=4$, $y=e(z)/E$, $Q=\Tr_K y$, where $z$ is the indicator
sum. Then $1-Q=\psi(z)/4$ for the signed rational row $\psi$,
with $\psi(z)\equiv\sum_X\psi(X)^2\equiv0\bmod2$ since all
five indicator coefficients are signs.
Lemma~\ref{li:constant} gives $1\ge Q\ge7/10$, hence $Q=1$.
Thus $\sum y_i^2/q_i=5$ by orthogonality.
Let $w$ sum the $y_i$ on the same two positions.
At even conductor apply the pair estimate instead to $q+y$,
using $|\widehat q+\widehat y|\le2/\sqrt c$
by Lemma~\ref{lem:rotation}. This gives
$7/4-2(v+w)\le1/\sqrt2$. But if $v<0.048$, Cauchy's inequality
on the two pairs gives
\[
 v+w\le v+v/t+\sqrt{(5-1/t)v(1-v/t)}
       <(7/4-1/\sqrt2)/2 .
\]
Taking the smaller pair proves \eqref{eq:desc-pair}.

\subsubsection*{Biquadratic fields}
Order the places by increasing $q_i$.
The $\alpha_i$ for $i=1,2,3$ must be in decreasing order.
Indeed for $\{i,j,l\}=\{1,2,3\}$,
\[
 0\le n_i=-(q_i-q_0)(\alpha_i-\alpha_0)
           -(q_j-q_l)(\alpha_j-\alpha_l).
\]
If $q$ is quadratic choose the order within the last tied pair
accordingly.
Index each quadratic character by the nonzero element of its kernel.
The three Fourier coefficients of $\alpha$ have the form
$(a,-b,-c)$ with $0<a<b<c$ and $A>b+c-a$.
To see the first sign, the second coefficient of $\alpha$ is
negative by the ordering, and the first two coefficients of $q$
are nonpositive. Since $2n_3=-\widehat q_1\widehat\alpha_1
-\widehat q_2\widehat\alpha_2\ge0$, the first sign follows,
strict even when $q$ is quadratic since then $L>0$.
The remaining comparisons follow by subtraction.

Write $\xi,\zeta$ for upper bounds on the first and third
Fourier magnitudes of $q$. By Fourier inversion,
$L=-a\widehat q_1+b(\widehat q_2+\widehat q_3)+(c-b)\widehat q_3
\le \xi a+\zeta(c-b)$ since $\widehat q_2+\widehat q_3\le0$.
Take both bounds equal to $B$. Since $A>b+c-a$ and
$b-a\ge4g/(b+a)>2g/A$ by \eqref{eq:desc-cong},
we get $a+c-b<A-2(b-a)<A-4g/A$. Hence
\[
  4s>(t-B)A+4Bg/A .
\]
For $g\ge8$ the right side is at least
$4\sqrt{gB(t-B)}>4t$. The odd-prime restriction therefore gives
$g=f=4$ and the same inequality forces $A<28$.

Write $A=4m$, $(a,b,c)=4(\sqrt u,\sqrt v,\sqrt w)$.
By \eqref{eq:desc-cong}, $u,v,w$ are distinct positive nonsquare
integers, with square product since the three characters multiply
to one. Moreover $u<v<w<m^2$ and
$\sqrt w+\sqrt v-\sqrt u<m\le6$.
Substituting in the bound on $L$ gives
\[
 3/4>(3/4-\zeta)m+(\zeta-\xi)\sqrt u
                    +2\zeta(\sqrt v-\sqrt u).
\]
Unless $u$ is twice a square, take $\xi=0.578$ and $\zeta=0.654$.
The right side exceeds
$0.096m+0.076\sqrt v+0.616/\sqrt v$, forcing $m\le3$.
The sole triple with square product left below nine is $(3,6,8)$,
which violates the radical sum.
Otherwise take $\xi=0.654$ and $\zeta=0.578$.
For $u=2,8,18,32$ use $m\ge3,4,5,6$ respectively.
Substitution excludes the first two even at $v=3,10$, and leaves
only $v=19,33$ respectively for the last two. Then $w\ge38,66$
by square product, impossible.

\subsubsection*{Cyclic fields}
Index by $\Z/4$. Write
\[
 (\alpha_i-\alpha_0)=(0,a,b,c),\qquad
 (q_i-q_0)=(0,l,m,n),
 \qquad h=a-c>0,\quad j=n-l\ge0 .
\]
Here we orient the cycle to have $a>c$, and $n_2=hj-bm\ge0$
gives the last sign. Write $w=b-a-c$, $v=m-l-n$ for the quadratic
coefficients. Put
\[
 W=|w|,\quad B_1=\min(B,1/\sqrt d),\quad
 B_2=\min(1/2,1/\sqrt d).
\]
We have $|v|\le B_1$ and $\sqrt{m^2+j^2}\le B_2$.
The conductor of the square divides that of the faithful
character. At even conductor the odd part is therefore divisible
by the odd part of $d$. The conductor is divisible by four.
If $2\mid d$, its dyadic part is at least sixteen since every
character modulo eight has square one. Thus $4d$ divides it.
In particular $L=-wv+2n_2$.

Since $n_1=l(b-a)+m(c-b)-nc\ge0$, if $b>c$ then
\[
 l(b-a-c)\ge m(b-c)+jc .
\]
Here $l=0$ would make $q$ rational. Equality $b=a+c$ forces
$m=j=0$ and hence $L=0$. Thus $w>0$, $m<l$, $v<0$ and $2h<A-W$.
If $b<c$, then $m(c-b)\ge l(a-b)+nc$. Since $l+n=0$ would force
$m=0$ by $n_2\ge0$, we have $m>l+n$. Thus $v>0>w$ and $h<W+b$.
We obtain the following two tests, respectively,
\begin{align}
 & 0<z\le B_1 W,\qquad L-z\in2\Z_{\ge0},\qquad
             L-z<B_2(A-W),\quad z=-wv\in\Z,\label{eq:desc-cyc-a}\\
 & L< W\min(B,\sqrt2 B_2).\label{eq:desc-cyc-b}
\end{align}
Indeed $2n_2\le2hj$ gives the first, while in the second
$n_2<Wj$ if $j>0$, and
$v+2j=m+j-2l\le\min(B,\sqrt2 B_2)$
by the adjacent pair bound. Here $m>0$ forces $j>0$.

In particular $4<A<4s/(t-B)$ and $A\ge4r$ since
$A\equiv4r\bmod g$ and $g\ge4r$.
If $g\ge13$ then $A\le17$ and $r\le4$.
For $A>4r$ only $g=f=13,A=17$ is possible, but then
$d\ge13$ and both tests force $L\le A\sqrt{2/13}$, impossible.
If $A=4r$, $W^2$ is a positive multiple of $4g$, so $g<4r^2$.
The odd-prime restriction excludes $r=2$ (only $g=14$)
and $r=3$. At $r=4$, $A=16$ fails the trace bound for $g=16$
with $f=4$, and for all $g\ge20$.

Here is the remaining arithmetic, displaying both tests before
the norm bound. Each entry in the last two columns is $(A,W^2)$.
\[
\begin{array}{cccll}
\toprule
g&f&A\text{ to try}&\eqref{eq:desc-cyc-a}&\eqref{eq:desc-cyc-b}\\
\midrule
4&4&8,12,16,20,24,28&(8,32),(12,128),(16,128)&(8,32),(12,128)\\
5&5&9,14,19&\varnothing&(9,45),(14,180)\\
8&4&8,16&(8,32)&\varnothing\\
8&8&12,20&(12,128)&(12,128)\\
9&9&13&\varnothing&\varnothing\\
10&5&8&\varnothing&\varnothing\\
\bottomrule
\end{array}
\]
To check the table, take $4<A<4s/(t-B)$ in its residue class,
replacing $B$ by $\sqrt{2/5}$ if $5\mid g$, since then $5\mid d$
and both tests give $L< A\sqrt{2/5}$. This also excludes $f=g=10$.
Take the nonsquares $0<W^2<A^2$ in the residue class
\eqref{eq:desc-cong}, with $d$ their squarefree part.
The radicand has no prime $3\bmod4$, since the quadratic
Dirichlet character is a square. In \eqref{eq:desc-cyc-a} only the
largest positive integer $z\le\min(B_1W,L)$ of the parity of $L$
needs testing. For example at $g=4$, $d\ge10$ would give $A<10$
while $W\ge4\sqrt{10}$. At $d=5$ write $W=4u\sqrt5$.
The first test forces $A<10$, and the second requires
$3(A/4-1)<4u\sqrt2$ with $u\sqrt5<A/4\le7$, impossible.
At $d=2$ write $W=4u\sqrt2$. Then
$3(A/4-1)< A/2+0.872u$, so the pairs $(A,u)$ to try are
$(8,1),(12,1),(12,2),(16,2),(20,3),(24,4)$.

The norm bound removes $(12,128),(14,180)$, and also
$(8,32)$ at $g=8$ since then $8\mid H<4$.
At $g=4$ the remaining $A$ are multiples of eight.
The products $P_\pm$ on the two opposite pairs are
$\beta\pm\gamma\sqrt2$ with $\beta,\gamma\in\Z$ and $\beta$ odd,
since their sum is $2\bmod4$. Their corresponding pair sums
are $2(A/4\pm u\sqrt2)$. Thus
\[
 N_{\Q(\sqrt2)/\Q}\big((A/4+u\sqrt2)^2-P_+\big)
\]
is odd. But it is twice a rational square. Indeed the field
element is one fourth of the squared difference of an opposite
pair, and the product of the two differences changes sign under
a generator of the cyclic group. This is impossible.

Finally take $g=5$, $A=9$, $W^2=45$. Then $H<81/16$ and
$H\equiv1\bmod5$, so $H=1$. The pair sums are
$(9\pm3\sqrt5)/2$, and their products $P_\pm$ have sum
$C\equiv2\bmod5$, with $C<(81+45)/8$.
Of $2,7,12$, the first would give $P_-=1$ exceeding the squared
half-sum, and the last fails $C^2-4\in5\Q^{\times2}$.
Thus $P_\pm=(7\pm3\sqrt5)/2$, assigned by the same half-sum bound.
The two squared differences $(35\pm15\sqrt5)/2$ have product
$25$, which cannot be five times a rational square.
This concludes quartic descent.

 \subsection{The full quintic orbit}\label{sec:desc-quintic}
At $k=5$ the Perron map realizes the ordinary ring as an order
in a cyclic quintic field of odd conductor $c$. All nontrivial
Dirichlet characters of this field have conductor $c$, so
$N(D)\ge\disc K=c^4$ by Lemma~\ref{lem:index} and the
conductor--discriminant formula \cite{Washington}.
By Lemma~\ref{lem:projection} and Parseval,
the five conjugates of $x$, in increasing order $x_i$, satisfy
\[
  \sum x_i=1,\qquad\sum x_i^2\le (1+4/c)/5 .
\]
If $c\ge25$, the latter bound is at most $29/125$. Cauchy's inequality on
the last four entries gives $x_1\ge1/25$, and on the first two
and last three gives $x_1+x_2>1/5$, since
$(1/5)^2/2+(4/5)^2/3>29/125$. Hence $x_2>1/10$, giving
$N(D)<25\cdot10^4<25^4$, impossible.
The only conductor below $25$ supporting a primitive
character of order five is $11$, by the local unit groups.
Thus $K=\Q(\zeta_{11})^+$.

Two is inert since $2$ has order five modulo signs at eleven.
If $2\mid N(D)$, write $D=2^a W$ with $a>0$ and $W$ a dyadic unit.
The image of the ordinary order in $\mathbb F_{32}$ is then
$\mathbb F_2$. Indeed the full residue field would imply maximality
at two by Nakayama's lemma, contrary to the discriminant.
The induction units $D/\sigma D$ therefore reduce to one.
Thus $W$ has residue one, making $\Tr(1/W)$ a dyadic unit, contrary
to $\Tr(1/W)=2^a$. Thus $N(D)$ is odd. As the signed
orbit is full, Lemma~\ref{lem:columns} gives descent.

 \section{Fixed simples and the near-group rules}\label{sec:small}
This completes spherical descent in every degree. From now on work
in a positive spherical conjugate. Recall also that if the universal
grading is trivial, every pivotal structure is spherical, since
the ratios of the two pivotal dimensions form a tensor automorphism
of the identity \cite[\S4]{BV}.

\subsection{Fixed simples}
For any two invertibles $g,h$ one has
\begin{equation}\label{eq:gpair}
 \langle I(g), I(h)\rangle
      =\#\{X:gX=hX\}.
\end{equation}
This follows by adjunction, commutativity and \eqref{eq:induct}.
If $g$ of order $p$ fixes a simple, the subcategory generated by
$g$ acts on the span of that simple. This rank-one module
trivializes the pointed associator, so $\nu_j(g)=[p\mid j]$.
The twists on $I(g)$ are then $p$th roots, each of total
dimension $D/p$, by \eqref{eq:insert} and positivity.

\begin{lemma}\label{lem:fixed}
If $|G|=p=2$ or $3$ and $G$ fixes all noninvertible simples,
their dimensions are integers divisible by $p$.
The induction labels of nontrivial group characters extended by
zero restrict to
\[
                  \one+\sum_{X\notin G}(d_X/p)\,X .
\]
Each other nonunit induction label restricts with one copy of
every invertible.
\end{lemma}
\begin{proof}
The $p-1$ extensions have codegree $p$. Fix $g\ne\one$ in $G$.
By \eqref{eq:gpair}, $I(g)$ has squared norm five and has
overlap $5-p$ with $I(\one)$. None of the $p-1$ labels can be
shared, since a single one would exhaust the twist-one weight.
The remaining $5-p$ nonunit labels must each be shared once.
Indeed for $p=2$ a repeated summand would use up the norm
at twist one, and for $p=3$ it would leave only one extra summand
for two more twists.

Let $B$ be a label of an extension $\rho$. On the other extensions
$\chi$ one has $\chi(FB)=1$, also true for $\rho$. On every
remaining row except $d$, symmetry gives
$\chi(FB)/f_\chi=\rho(FA_\chi)/p=0$.
At $d$ the ratio is $1/p$. Apply \eqref{eq:tau} to $FB\cdot X^*$
to get the displayed multiplicity for $X\notin G$.
\end{proof}
In particular three invertibles force integrality, since a group
of order three fixes each of the two remaining simples.

\subsection{Four invertibles}
The nonintegral cases have the rules $G+m$ with
$d=d_X$ irrational, $d^2=4+md$ and $D=8+md$.
A nontrivial character of $G$ extended by zero has codegree four.
Thus $D/4\in\Z+\Z d$ by restriction of its label. Write $m=4a$
with $a>0$. Put $b=\#\{g:g^2=1\}$, either two or four.
For $c=\disc K$, $x=1/D$, $y=(b+\nu_X d)/D$ we have
\[
 d=2a+2\sqrt{a^2+1},\quad
 \Delta=x'-x=\frac a{4\sqrt{a^2+1}},\quad
 y+y'=b/4,\quad \Gamma=y'-y=b/4-2y.
\]
In fact $d/D=1/(4\sqrt{a^2+1})$ changes sign under conjugation.
The projection gives $c\le16(1+1/a^2)$. For $a\ge3$ this leaves
$c=5,8,12,13,17$. Since $D=4+d^2$ and $d>12$,
\[
            \Delta>0.237,\qquad
 \Gamma\ge1/2-2(2+d)/(4+d^2)>0.31 .
\]
Lemma~\ref{lem:rotation} gives $2\Delta+|\Gamma|\le2/\sqrt c$
at even conductor and $|\Gamma|\le1/\sqrt c$ at odd conductor.
This leaves only five, where $4\Delta+\Gamma\le3/\sqrt5$.
For $a\ge5$ already $d>20$, $\Delta>0.245$, $\Gamma>0.39$,
a contradiction. Neither $a=3$ nor $4$ gives this field.
At $a=2$ the conductor is five, and $b=4$ violates the same
inequality. We treat $C_4+8$ below. This leaves $a=1$.
Both resulting rings have unitary models by
\cite[Examples~9.5--9.6]{Izumi}.
\paragraph{Excluding $C_4+8$.}
Here is a short proof of \cite[Proposition~4.2]{MengYu}.
We retain the Verlinde obstruction of Meng and Yu and use the two
vacuum rows for the remaining case.

Let $g$ generate $C_4$ and $X$ be the other simple. Write
$d=4+2\sqrt5$, $D=8(1+d)$, $x=1/D$, and $A$ for the conjugate of
the vacuum $P$ under the nontrivial automorphism of $\Q(\sqrt5)$.
Then $x+x'=1/4$, $xx'=1/320$ and $\Delta=x'-x=1/(2\sqrt5)$.
The rows $S_{P,W}=\dim W/D$ and $S_{A,W}=S_{P,W}'$ are conjugate.

Induction gives $\langle I(k),I(l)\rangle=4[k=l]+1$ for $k,l\in C_4$.
Besides $P,A$ with restrictions $\one,\one+2X$, $I(\one)$ contains
three labels of dimension $D/4=2+2d$ with restrictions $\one+k+2X$,
one for each $k\ne\one$. For $k$ of order four, each fourth root
has weight $D/4$ in $I(k)$ by the indicator formula, as $k$ fixes
$X$. Thus its five squares of multiplicities must be five ones.
Any shared label here contributes at least two to the constant
coefficient of the weight $2+2d$ in the basis $1,d$.
Every summand lies over $k$, so the shared label exhausts that
twist. It lies over just the two invertibles and has dimension $D/4$.
This accounts for five pairs. The sixth, $\one,g^2$, was already
determined by $I(\one)$. Each $I(k)$,
$k\ne\one$, has two further distinct summands by its squared norm,
restricting to $k+bX$ with the two $b$'s summing to two.

If there is no central invertible except $P$, these further labels
have dimension $1+d$. Thus $S_{A,W}^2=S_{P,W}^2$ away from $P,A$,
since $d/D=1/(4\sqrt5)$ for restrictions supported just on $X$.
For a label $Z$ of dimension $1+d$, Verlinde applied to $A^2-\one$
would give
\[
 [A^2:Z]=(x'^2-x^2)(1/x-1/x')/8=1/2.
\]
Thus the center has a nontrivial invertible. Forgetting embeds
its invertible group in $C_4$, since a lift of $\one$ defines a
tensor automorphism of the identity and the universal grading
is trivial by Lemma~\ref{lem:proper}. There is therefore a
central involution $h$ over $g^2$. It fixes the overlap label above
$\one,g^2$, which corresponds to the character of order two on
$C_4$ by self-duality. Its monodromy with this label is therefore
one, by the induction row formula. Balancing gives $\theta_h=1$.

Put mass $m_W=(S_{P,W}-S_{A,W})^2/2$ at $\theta_W$.
These rational masses sum to one. Their first two moments are
$-\Delta$ and $y-y'$ by $S\Theta S=\Theta^{-1}S\Theta^{-1}$ and the rotation
formula, with $y=(2+\nu_X d)/D$. In particular
$y-y'=(\nu_X-2)\Delta$.
The signs $S_{h,W}/S_{P,W}$ split the mass in halves by
orthogonality, since translation by $h$ takes the row difference
to the orthogonal difference for $h,hA$. On the negative part
it pairs opposite twists with equal masses. The positive part,
normalized to mass one, thus has first moment $-1/\sqrt5$.
It includes $P,A,h,hA$ at twist one, each of normalized mass $1/20$,
since $h$ has trivial monodromy with $A$.

The remaining $4/5$ of the normalized positive mass has average $-(1+\sqrt5)/4$.
Under normalized cyclotomic trace to $\Q(\sqrt5)$ any root of
unity has $\sqrt5$-coefficient of modulus at most $1/4$.
Indeed at exact five-part five the average is
$(-1\pm\sqrt5)/4$ times a rational factor of modulus at most one,
the average of the prime-to-five part. Otherwise the coefficient
vanishes. Thus both coefficients of the required average force
primitive fifth roots alone. Squaring acts by conjugation on
these roots' periods, so the normalized positive second moment
is $1/\sqrt5$. The normalized negative second moment is therefore
\[
 2(y-y')-1/\sqrt5=(\nu_X-3)/\sqrt5 .
\]
Its $\sqrt5$-coefficient has modulus at least $2/5$, contradicting
the bound $1/4$ for either sign of $\nu_X$.
 
 \section{The integral rings}\label{sec:five-integral}
Here is a direct account of the nine integral rings of
\cite[Theorem~1.1]{ABDP}. Assume all $d_X$ integral.
Each central dimension $D/f$ is then integral,
so $f$ is an integer dividing $D$. The five reciprocals sum to one. In particular,
if the remaining mass is $r$ on $m$ rows, the next smallest
denominator lies in $(1/r,m/r]$ for $m>1$. Write
$\nu=\sum_X\nu_2(X)X$. On rows of odd codegree its value is
one by Lemma~\ref{lem:coprime}. We call an invertible simple a line.

The pointed ring is $\Z[C_5]$. With four invertibles the last
dimension divides four. When it is two we have the two
Tambara--Yamagami rings \cite{TambaraYamagami}, with unitary
models by \cite[Corollary~4]{EvansGannon}. When it is four the
near-group multiplicity is three, forcing $G=C_4$ by the
maximal case of \cite[Theorem~1.2]{Siehler}, see also
\cite[Theorem~A.14(ii)]{OstrikRank3}. This is the
representation ring of $\operatorname{AGL}(1,5)$.

\subsection{Two invertibles}
Let $g$ be the involution. If it fixes all noninvertibles, their
dimensions are even by the fixed-point argument, so $D\equiv2\bmod4$.
The sole row negative at $g$ has codegree two. By
Lemma~\ref{lem:fixed} the three other non-Perron induction labels
restrict to objects containing both $\one,g$ once.
Hence $D/f$ is even and $f$ odd on these three rows. Since $\nu_2(g)=1$
by Lemma~\ref{lem:sign}, $\nu-(\one+g)/2$ vanishes off the Perron row. Its unit coefficient makes it half the regular
class $\sum d_X X$, so all three noninvertibles have dimension two
and are self-dual. For each, write $X^2=\one+g+\sigma(X)$.
A fixed point of $\sigma$ would give a fusion subcategory of
dimension six, impossible since $6\nmid14$
\cite[Theorem~7.17.6]{EGNO}. For $X,Y$ distinct, reciprocity determines their own
multiplicities in $XY$ by the arrows between them. The multiplicity
of the third object is constant by symmetry, so each pair carries
one arrow. This gives the cycle of $\Rep(D_{14})$.

Otherwise $gX=Y$, $gZ=Z$. The two rows negative on $g$ have values
$\lambda,-\lambda,0$ on $X,Y,Z$. In $XX^*=\one+aX+bY+mZ$ we get
$|\lambda|^2=1+(a-b)\lambda$, rational since $f=2+2|\lambda|^2$.
If $a\ne b$ this makes $\lambda$ a rational unit, impossible in
that equation. Thus both codegrees are four. Hence $D$ is divisible
by four, forcing $d_Z$ even and $d_X$ odd, so $D\ge24$.
The two remaining denominators $u\le v$ satisfy
$1/u+1/v+1/D=1/2$. Thus $u=3,4$, and
$v=6D/(D-6)$ or $4D/(D-4)$. In the first case $6<v\le8$,
and $v=7$ gives $D=42$, contrary to $4\mid D$. In the second
case $4<v<5$. Thus $D=24,u=3,v=8$.
Consequently $d_X=3,d_Z=2$. Dimensions and reciprocity give
\[
 Z^2=\one+g+Z,\qquad XZ=X+Y,\qquad XX^*=\one+X+Y+Z.
\]
The choices $X^*=X,Y$ give $\Rep(S_4)$ and ring no.~11
of \cite[\S3.5]{LPR}, respectively.

\subsection{Three invertibles}
Write $\Lambda=\sum_{g\in G}g$. For a dual pair $X,Y$ their common
dimension divides three by $XY$, giving
$XY=\Lambda+X+Y$, $X^2=X+2Y$ by reciprocity.
This is $\Rep(C_7\rtimes C_3)$ for the faithful action.
Otherwise $X,Y$ are self-dual of dimensions $3u,3v$ by the
fixed-point argument. Now $D$ is even since odd $D$ would give
$\nu=\one$. Thus $D=3+9(u^2+v^2)\ge48$.

The two nontrivial characters of $G$ extend by zero, of codegree
three. The remaining denominators $a\le b$ satisfy
$1/a+1/b+1/D=1/3$. For $D\ge48$ one has $4\le a\le6$,
with $b=13,\ldots,16$ at four, $b=8$ at five and none at six.
Comparing the sum of squares leaves
\[
 (D,a,b,d_X,d_Y)=(48,4,16,3,6),\quad(120,5,8,6,9),
 \quad(156,4,13,3,12).
\]
At $D=156$ the row of codegree thirteen takes $3,-1$ on $X,Y$
by norm and orthogonality. Its value on $\nu$ cannot be one.

In the other cases the rows for $a,b$ are rational. Their
$S$-entries against both rows of codegree three vanish. Indeed multiplying
by either coprime denominator gives algebraic integers and these
entries are rational of modulus below one. Thus both corresponding
labels forget to objects containing each invertible once.
At $D=120$ the label of codegree eight therefore forgets to $\Lambda+2X$ by dimension.
Its value on the row of codegree five is nonzero since that row has values
$\pm1$ on $X,Y$, contradicting the same coprimality argument.

At $D=48$ the label of codegree sixteen has dimension three
and therefore restricts to $\Lambda$. For the induction label
$A$ of codegree four put $\beta_W=4S_{A,W}$. Its entries on
induction are $1,0,0,3$ at the vacuum, the two labels of codegree
three, and the label of codegree sixteen. Thus $\beta_A=0$
since the induction sum is fixed by $S$. The squared entries
have total mass sixteen and first twist moment $4\beta_A=0$
by $S\Theta S=\Theta^{-1}S\Theta^{-1}$. Already
$1^2+3^2=10$ lies at one, more than half the mass, a contradiction.

\subsection{No nontrivial invertible}
Here $D\ge17$. Codegree two is impossible by orthogonality to $d$.
Suppose first that three occurs twice. Each such row has at least
two nonzero nonunit entries by orthogonality. Averaging the squared
moduli over conjugates gives at least one at each such position
by the integral norm. Hence exactly two occur, of modulus one.
A nonreal row would use a dual pair whose common dimension divides
one by orthogonality. Thus both rows have entries $0,\pm1$.

The two supports outside the unit meet in one place $A$, with
opposite signs there. Let $B,C$ be the other two places and $Z$
the last simple. Orthogonality gives dimensions $t,t+1,t-1,u$
in order, with $t\ge3$. Thus $D=3t^2+3+u^2$ and $3\mid u$.
Both rows vanish on $ZZ^*$ and $BC$. Hence the coefficients of
$A,B,C$ in $ZZ^*$ are $j,j+1,j-1$, and in $BC$ they are equal.
Thus $u^2\ge3+3t$, so $u\ge6$. Taking dimensions of $BC$
modulo three gives $3\mid t^2-1$.
This gives $D\ge66$ and $D\equiv6\bmod9$, impossible by the
preceding denominator calculation, which leaves only $84,120,156$
above $65$.

Otherwise three occurs at most once. With none, at least three
denominators equal four, giving $D=20$. With one the next two
denominators are $4,4$ or $4,5$ since $D\ge17$.
These give $D=24,60$ respectively by divisibility.
Neither $19$ nor $23$ is a sum of four squares of integers at
least two. At $60$ the dimensions and denominators are
$(1,3,3,4,5)$ and $(3,4,5,5,60)$.
The rational row of codegree four is $(1,-1,-1,0,1)$ by orthogonality.
The one of codegree three is $(1,0,0,1,-1)$. Indeed at each
nonunit $X$, character inversion makes
$-5(d_X/60+\chi_3(X)/3+\chi_4(X)/4)$ the integral sum of
the two values for codegree five.
At a simple of dimension three
these values sum to one and their squared moduli sum to three. A conjugate pair
would have squared modulus $3/2$, impossible for an algebraic integer.
Thus both rows are real.
The two orthogonal rows are now determined up to exchange by
their common squared length and unit entries. These are precisely
the characters of $\Rep(A_5)$.
 \section{Two modifications of representation and quantum-group rings}
\label{sec:models}
We complete the weakly integral case and give two realizations
that explain the nontrivial duality permutations. The rings were
constructed in \cite[\S\S4.2 and 4.4]{LPR}. The second construction
below uses Morita equivalence with a pointed category.

\subsection{Strictly weakly integral categories}
Suppose $D\in\Z$ and some $d_X$ is irrational. Every conjugate of
each $d_X$ is $\pm d_X$ by the sum of squares and Perron domination.
Thus $d_X^2\in\Z$. The signs grade the category by the square
classes of these integers. The neutral component is integral.
The grading group has order two or four, and its components
have equal dimension. At order four, neutral rank one forces
pointedness and neutral rank two gives three singletons of the same
dimension $\sqrt2$ in three different square classes, impossible.

The grading therefore has order two. The neutral component is
nontrivial and has a nonunit invertible. Indeed integral categories
of ranks two through four have such an invertible, as recalled
in Lemma~\ref{lem:generator} below. The preceding fixed-simple
and near-group arguments leave only $G=\{\one,g\}$ with
$gX=Y$, $gZ=Z$. If $X,Y$ were integral, $XX^*$ would have
dimension $1+nd_X$ for some integer $n$, forcing $d_X=1$.
Hence $X,Y$ are exterior, and $Z$ must be neutral since the
exterior dimension exceeds two. Then $Z^2=\one+g+Z$, $d_Z=2$
and $d_X=d_Y=\sqrt3$. Reciprocity now gives
\[
       XX^*=\one+Z,\qquad XZ=YZ=X+Y .
\]
Together with $Y=gX$ these determine both rules according as
$X^*=X$ or $Y$.

The self-dual ring is $\SU(2)_4$, with $g$ of label four.
For the other, take the fusion subcategory of
$\SU(2)_4\boxtimes\Vec_{C_4}$ on pairs $(i,j)$ of equal parity.
The order-two object $L=(4,2)$ has a central structure from the
braiding, with the ordinary symmetric braiding on the second
factor. Its self-braiding is trivial since the level-four
invertible has twist one and positive dimension one.
Thus $B=\one+L$ is the regular algebra of a central $\Rep(C_2)$.
Pass to $B$-modules with tensor product over $B$
\cite[Theorem~8.23.3]{EGNO}. The action of $L$ is free, so the free
modules of simple objects are simple by adjunction, one per orbit.
They exhaust the simples since separability makes every module
a summand of a free one. Using representatives with $j=0,1$ identifies the product of two
odd objects with their old product multiplied by $g$, since
$(i,2)\sim(4-i,0)$. This exchanges the duals of the two exterior
simples, as desired.

\subsection{The non-self-dual ring of dimension 24}
Let $H=S_3\subset S_4$ be the stabilizer of $4$, and
$\pi:S_4\to H$ the retraction obtained by quotienting by the
normal Klein four-group of double transpositions and the identity.
For the complex permutation representation $P$ on four letters put
\[
 [\omega]=c_2(P)-\pi^*c_2(P|_H)
       \ \in H^4(BS_4,\Z)\cong H^3(S_4,U(1)).
\]
The isomorphism follows from the exponential sequence for a finite
group. The class vanishes on $H$. On the cyclic subgroup generated
by a transposition it also vanishes by conjugacy. On the subgroup
generated by a double transposition it is nonzero. Indeed
$\pi$ kills that element and $P$ has two negative eigenlines there.
The Whitney formula gives the square of the generator of
$H^2(BC_2,\Z)$, nonzero in degree four. On an involution $b$
the value $\omega(b,b,b)$ is unchanged by normalized coboundaries.
The two classes on $C_2$ give the two signs, as witnessed by the
cocycles $1$ and $(-1)^{ijk}$ on $i,j,k\in\Z/2$.

By Natale's adaptation result
\cite[Proposition~2.5 and Remark~2.6]{Schau} take a normalized
cocycle with $\omega|_{S_4\times S_4\times H}=1$. Projecting
to phases makes it unitary. Form the category of
$\C[H]$-bimodules in $\Vec_{S_4}^\omega$.
This is a Morita dual. The double coset $H$ gives $\Rep(H)$.
For $a=(14)$ the other double coset $HaH$ has stabilizer
$H_a=H\cap aHa^{-1}=\langle(23)\rangle$. Its two irreducible projective
representations are one-dimensional, giving two simples of dimension
$[H:C_2]=3$. Tensoring by the sign character exchanges them.
For either simple the adapted indicator formula
\cite[Theorem~4.2, (4.6)]{Schau} reduces to
\[
              \nu_2=\frac12\sum_{b\in aH,\ b^2\in H_a}
                                   \omega(b,b,b)^{-1}=0 .
\]
Indeed the condition on the square forces $b$ to exchange $1$
and $4$, leaving just $a$ and $a(23)$, both involutions. Their
squares act trivially and the two cocycle values are $1,-1$
by the restrictions just computed. The dimension-three objects
are therefore dual to one another. The integral classification
above identifies the ring.

Both constructions preserve unitarity. The algebras are the
standard separable $\mathrm C^*$-Frobenius algebras of the indicated
finite groups, with the relative tensor products obtained by the
orthogonal averaging projections.

 \section{An involution exchanging two simples}\label{sec:action}

After the descent in Section~\ref{sec:descent} we can use both
parts of the following refinement of Lemma~\ref{li:three}.

\begin{liresult}[Splitting and ramification {\cite[Corollary~6.14 and Theorem~6.18]{LI}}]\label{li:threecases}
Let $\cC$ be spherical of rank five with irrational $D$ and an
ordinary character of codegree three.
If three splits in $K$, then besides this row and the dimension
pair there is a rational row of codegree $h\ge12$ with
$\Tr_{K/\Q}(1/D)=1/h$.
If three ramifies in $K$, the Frobenius--Perron dimensions are
$1,1,2,3+2\sqrt3,3+2\sqrt3$, and $D=48+24\sqrt3$.
\end{liresult}

\begin{proposition}\label{prop:action}
Suppose $D$ is irrational, $|G|=2$, and the nontrivial invertible
$g$ exchanges $X,Y$ and fixes $Z$. There are two rings.
Both are self-dual. With $V=X+Y$ the products determining them are
\[
\begin{array}{@{}cclll@{}}
\toprule
D & \mu & X^2=Y^2 & XZ=YZ & Z^2\\
\midrule
15+5\sqrt5 &1&\one+X+Z & V+Z &\one+g+V+Z\\
48+24\sqrt3&3&\one+3V+Z & V &\one+g+Z\\
\bottomrule
\end{array}
\]
In each row $XY=gX^2$.
\end{proposition}

\begin{proof}
Write $w=d_X=d_Y$ and $z=d_Z$. Since $Z$ is self-dual,
reciprocity gives
\[
 XX^*=\one+aX+bY+mZ,\qquad XZ=mV+rZ,\qquad
 Z^2=\one+g+rV+lZ .
\]
Put $n=a+b$, $t=a-b$. In the two character rows negative on $g$,
the values on $X,Y,Z$ are $\lambda,-\lambda,0$. If $X^*=Y$,
then $t=0$ and $\lambda=\pm i$. Otherwise $\lambda^2=1+t\lambda$.
In both cases the codegrees $2(1+|\lambda|^2)$ have reciprocal
sum $1/2$.

\paragraph{The rational row.}
The $g=1$ summand has dimension three. If the dimension character
had degree three, $1,w,z$ would form a rational basis of its field.
Then the two negative-row codegrees would be rational, since they
are at most quadratic and must lie in this cubic field. Hence $t=0$
and both are four. Indeed a nonzero $t$ gives irrational $\lambda$
and $\lambda^2$. Central induction would put $D/4$ in
$\Z+\Z w+\Z z$, impossible since
\[
 D=2+2w^2+z^2=6+2(n+r)w+(2m+l)z .
\]
Thus $K=\Q(w,z)=\Q(D)$ is quadratic, of discriminant $c$.
The remaining row positive on $g$ is rational, say
$\chi=(1,1,u,u,v)$ in the order $\one,g,X,Y,Z$.
Orthogonality and the products give
\begin{equation}\label{eq:action-row}
 2+2uw+vz=0,\quad
 u^2=1+nu+mv,\quad uv=2mu+rv,\quad v^2=2+2ru+lv.
\end{equation}
Here $u,v$ are coprime integers, $v\ne0$ since $w>1$,
and $uv<0$ if $u\ne0$.

\paragraph{The two rotation traces.}
Put $f=2+2u^2+v^2$ and use primes for quadratic conjugation.
Write $\nu$ for the vector of second indicators, with
$\nu_{\one}=\nu_g=1$ by Lemma~\ref{lem:sign}. Set
\[
 x=1/D,\quad y=x\sum_T \nu_T d_T,\quad
 s=x+x'=\tfrac12-1/f,\quad Q=y+y'=1-\chi(\nu)/f .
\]
Indeed the negative rows cancel on $\nu$ in the character
expansion of its unit coefficient. Thus $|y|\le\sqrt{5x}$,
$Q\ge 1-\sqrt{5/f}$ and, by Lemma~\ref{lem:coprime},
$Q=1-1/f$ when $f$ is odd.
For $\Delta=x'-x>0$, $\Gamma=y'-y$,
Lemmas~\ref{lem:projection} and~\ref{lem:rotation} give
\begin{equation}\label{eq:action-rot}
 c\Delta^2\le1,\qquad
 \begin{cases}
  |\Gamma|\le1/\sqrt c & (c\text{ odd}),\\
  2\Delta+|\Gamma|\le2/\sqrt c & (c\text{ even}),
 \end{cases}
 \qquad 4\Delta+\Gamma\le 3/\sqrt5\quad(c=5).
\end{equation}

The central dimension $D/f$ has positive integral norm $L$ and
trace $(f-2)L/2$. If $f\ge11$, then $DD'=f^2L\ge242$.
Indeed $L$ is even for odd $f$, and the first possible even
$f\ge11$ is at least sixteen by coprimality. Hence
\[
 \Delta^2=s^2-4/(DD')\ge (9/22)^2-4/242>(3/8)^2 .
\]
Thus $c=5$ and $x=1/(DD'x')<1/90$, contradicting
\[
 4\Delta+\Gamma>\tfrac52-\sqrt{5/11}-2\sqrt{5/90}>3/\sqrt5.
\]

\paragraph{The cases $f=5,8$.}
When $u\ne0$ only $|u|=1$ and $v=-ju$ with $j=1,2$ remain.
Then \eqref{eq:action-row} gives $z=2(w+u)/j$, $n=jm$,
and $m>0$ since $w>1$. Put $A=(w-w')^2$.
The three orthogonal rows
$(\sqrt2,\sqrt2 w,z)$, its conjugate and $(\sqrt2,\sqrt2 u,v)$
have squared lengths $D,D',f$. Subtract the first row from the
second to compute the squared determinant, giving
\[
 DD'=4fA/j^2,\qquad w^2=1+(j+2/j)mw+2um/j.
\]
For $j=1$, we have $A=9m^2+8um+4$ and $5\mid A$ by integrality of
$L$. Thus $um\equiv-1\bmod 5$. If $m\ge4$, then $w>11$, $z>20$
and $D>600$. Hence $\Delta>1/4$ and
$\Gamma\ge4/5-2\sqrt{5x}>3/5$, contrary to \eqref{eq:action-rot}.
Thus $m=1$, $u=-1$, and $n=r=l=1$. Since $n$ is odd, $X$ is
self-dual. Relabel to take $a=1$. This is the first row.

For $j=2$, $A=9m^2+4um+4$ is divisible by eight, so $m\ge2$ and
$A\ge32$. This polynomial has no zero modulo five, whence $c\ne5$.
Now $\Delta^2=9/64-1/(2A)\ge1/8$, forcing $c=8$, $A=32$ and
$\Gamma=0$. Thus $m=2$, $u=-1$, $w=3+2\sqrt2$, $z=w-1$,
$D=16w$. But
\[
 16y=\nu_X+\nu_Y+\nu_Z+(2-\nu_Z)/w
\]
is irrational, a contradiction.

\paragraph{The case $u=0$.}
Here $z=2$, $v=-1$, $m=l=1$, $r=0$ and $w^2=3+nw$.
The rational row has codegree three, with $s=1/6$.
By Lemmas~\ref{li:three} and~\ref{li:threecases} three ramifies,
since splitting would require $s\le1/12$. The ramified list
in Lemma~\ref{li:threecases} gives $c=12$, $w=3+2\sqrt3$
and $D=48+24\sqrt3$, so $n=6$.

A nonzero $t$ would give the same
field $\Q(\sqrt{t^2+4})$ from a negative-row codegree,
impossible modulo three. Thus $a=b=3$.

If $X^*=Y$, then $y\le4x$ and
$2\Delta+\Gamma\ge1-12x>2/\sqrt{12}$.
This establishes the second row.
\end{proof}

\paragraph{Realizations.}
The first row has labels $0,8,2,6,4$ in
$\Ad(\mathrm{SU}(2)_8)$, in the order $\one,g,X,Y,Z$.
For the second row use the near-group type observed by Liu
and Snyder \cite[remark before Definition~10.1]{LiuYB}.
The equivariantization consists of objects with compatible
isomorphisms from their translates under the action.

\begin{liexample}[An involution on $C_3+6$ {\cite[Example~6.23]{LI}}]\label{li:action}
There is a unitary $C_2$-action on Izumi's unitary near-group
category of type $C_3+6$ that inverts $C_3$ and fixes the
noninvertible $\rho$. In the equivariantization the unit
gives $\one,g$, the object $\rho$ gives $X,Y=gX$, and the free
orbit gives $Z$. With $V=X+Y$ one has
\[
 g^2=\one,\qquad gZ=Z,\qquad X^2=\one+Z+3V,\qquad
 XZ=V,\qquad Z^2=\one+g+Z .
\]
\end{liexample}

These are precisely the second set of products in
Proposition~\ref{prop:action}. For the labelling by orbits and
stabilizer representations see \cite[Corollary~2.13]{BurciuNatale}.

 \section{Generators when the unit is the only invertible}\label{sec:perfect}
We call a category \emph{perfect} if its only invertible simple is
$\one$. The integral case was treated in Section~\ref{sec:five-integral}.
We now assume perfectness and irrational $D$.

\begin{lemma}\label{lem:generator}
An integral fusion category of rank two, three or four has
a nonunit invertible. In a perfect category of rank five with
irrational $D$, each nonunit simple generates, and its dimension
is irrational. Either the ring is $\Ad(\SU(2)_9)$, of degree five,
or every nonunit dimension is greater than two and $D>17$.
\end{lemma}
\begin{proof}
In the smaller integral ranks the complexified ring is commutative
by semisimplicity and the dimension count. Its formal codegrees
are integers by central induction in the positive category.
Codegree two would be unique except at rank two with both
dimensions one. A unique such row is rational, hence forces an
invertible by orthogonality. Without nonunit invertibles the
other reciprocals besides $1/D$ sum to at most
$1/3+1/3+1/4$ in rank four, or $2/3$ in lower ranks.
These upper bounds contradict $D\ge1+4(\rank\cC-1)$.

In rank five Lemma~\ref{lem:proper} now forces every nonunit
simple $X$ to generate. So does $XX^*$, which has a nonunit
summand. The graph on two copies of the basis with adjacency matrix
\[
       \begin{pmatrix}0&N_X\\N_X^{\mathsf t}&0\end{pmatrix}
\]
is connected, since $N_X N_X^{\mathsf t}=N_{XX^*}$ connects
the first side and no vertex is isolated. The dimension vector
on both sides is a Perron vector of eigenvalue $d_X$. Its line
is defined over $\Q(d_X)$, so normalizing at the unit gives
$\Q(d_X)=K$.

If $d_X<2$ the graph is $A_{10}$. For completeness, norm below
two precludes a doubled edge, a cycle, a vertex of degree four,
or two trivalent vertices. For the last obstruction take a path
between them and two more edges at each end. Values two along
the path and one at the leaves give eigenvalue two.
With a unique trivalent vertex, the three arm lengths $a\le b\le c$
sum to nine. Eliminating the path blocks in twice the identity
minus the adjacency matrix gives
$\sum_{j=a,b,c}1/(j+1)>1$, with repetitions counted.
Only $(1,1,7)$ works and its bipartition is unbalanced.
Thus we have the path. Its Perron vector has entries proportional
to $\sin(j\pi/11)$ at $j=1,\ldots,10$. The units are endpoints,
and equal dimensions pair the reflected positions. Multiplication
by $X$ is therefore the five-vertex path with a loop at the last
vertex. Starting at the unit, the rule successively expresses
every class as a polynomial in $X$. This is multiplication by
label $8$ in the even part of $\SU(2)_9$ in order $0,8,2,6,4$,
with $d_X=2\cos(\pi/11)$ of degree five.
\end{proof}

\begin{lemma}\label{lem:smallrows}
There is no codegree two, and there are no two rational rows of
codegree four. For a real quadratic pair of common codegree $h$
and field discriminant $\Delta$, we have $\Delta\le h$ and
$\Delta\mid 2h$ if $h$ is rational. A nonreal pair has common
codegree $h\ge7$ congruent to zero or three modulo four.
In particular among two complementary rows, codegree three or
four implies a rational row.
\end{lemma}
\begin{proof}
Codegree two is impossible as above. Rational four-rows have
three entries of absolute value one outside the unit. Distinct
supports would overlap in three positions including the unit.
For equal supports orthogonality leaves their sum supported at
the unit and one other position, forcing an invertible.
For a quadratic pair the squared distance is both $2h$ and
$\Delta\sum_i b_i^2$ for integers $b_i$. At least two coordinates
differ by orthogonality to $d$.

There can be only one dual pair $X,X^*$ since otherwise the
dimension orbit would contain just one real row.
Let $Y,Z$ be the other nonunits. The rank-one anti-invariant
lattice $\Z(X-X^*)$ is preserved by $Y,Z,X+X^*$.
These act by integers $u,v,j$, which are the values of the
nonreal rows on those classes. Orthogonality to the conjugate
gives
\[
 \chi(X)=(j+\sqrt{-h})/2,\qquad h=2+2u^2+2v^2+j^2
\]
up to conjugation. Integrality of $(j^2+h)/4$ gives the congruence.
At $h=3$ we get $u=v=0$, $j=\pm1$ and $d_X=1$.
At $h=4$ just one of $u,v$ has modulus one and the other and $j$
are zero, also forcing an invertible.
\end{proof}

\begin{lemma}\label{lem:three-block}
In a perfect category of rank five with irrational $D$
there is no character of codegree three.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:comm} all characters are one-dimensional.
If one has codegree three, then $K$ is quadratic and three
splits or ramifies by Lemma~\ref{li:three}. At ramification
Lemma~\ref{li:threecases} gives a second invertible. In the split
case the same lemma gives a fourth row of codegree $h\ge12$
with $\Tr_K(1/D)=1/h$. By \eqref{eq:tau} the fifth codegree
has reciprocal $2/3-2/h\ge1/2$. This codegree is a rational algebraic integer
strictly greater than one, so it equals two, contradicting
Lemma~\ref{lem:smallrows}.
\end{proof}

 \section{The quadratic field}\label{sec:perfect-q}
\begin{proposition}\label{prop:perfect-q}
There is no perfect category in quadratic degree with all nonunit
dimensions irrational and greater than two.
\end{proposition}

We prove this in the positive conjugate. Write $c=\disc K$,
$N=DD'$, $s=x+x'$ with $x=1/D$, and $\Delta=x'-x>0$.
Writing $d_i-d_i'=b_i\sqrt c$ gives
\begin{equation}\label{eq:qstart}
  sN=D+D'=c\sum b_i^2\ge4c,\qquad
  \Delta^2=s^2-4/N\ge s^2-s/c
\end{equation}
by row orthogonality. Write $y=d(\nu)/D$, $Q=y+y'$ as before,
so $|y|\le\sqrt{5/D}$. At $c=5$ Lemma~\ref{lem:rotation} gives
\begin{equation}\label{eq:q5rot}
  4\Delta+Q-2y\le3/\sqrt5 .
\end{equation}

We will also use a squareclass observation. The absolute discriminant
of the ordinary order is the product of the five codegrees, by taking
the determinant of the character table times its conjugate transpose.
It equals the product of the absolute field discriminants times a
square. At a prime unramified in $K$, $N$ has even valuation, since
$D/D'$ is a unit. The same applies to any conjugate pair of codegrees
in $K$.

\subsection{A second pair of irrational codegrees}
Suppose the three remaining codegrees are $f,H,H'$ with $f$ rational
and $H>H'$ irrational. Their rows are respectively rational and
conjugate over $K$, as the two rows over $D,D'$ are already accounted
for. Put $r=1/H+1/H'$. As in \eqref{eq:qstart},
$H+H'=c B$ where $B\ge2$ is integral, since a row difference supported
at one position cannot be perpendicular to $d$. By
Lemma~\ref{lem:projection}, with $z=s+r=1-1/f$,
\[
 1\ge c\big(\Delta^2+(1/H-1/H')^2\big)
 \ge c(s^2+r^2)-s-2r\ge cz^2/2-3z/2-1/(8c).
\]
Lemmas~\ref{lem:smallrows} and~\ref{lem:three-block} give
$f\ge4$ and hence $z\ge3/4$, forcing $c=5$.

For $J=D,H$ put $T_J=J/J'+J'/J$. As $J/J'$ is a totally positive
unit greater than one in $\Q(\sqrt5)$, its trace is $3,7$ or at
least $18$, by taking powers of $(3+\sqrt5)/2$. We have
\[
 (1/J-1/J')^2=(1/J+1/J')^2\,\frac{T_J-2}{T_J+2},
 \qquad (J+J')^2=(T_J+2)JJ' .
\]
If $T_H\ge18$, then $T_D\ge18$ is impossible since
$4(s^2+r^2)/5>1/5$. At $T_D=3$ we have $s\le5/20=1/4$,
so $r\ge1/2$ is already too large. At $T_D=7$ we have
$3\mid D+D'$ and $5\mid D+D'$, whence $s\le9/30$.
Again $5s^2/9+4(3/4-s)^2/5>1/5$ on this interval.

At $T_H=7$, $3\mid B$ and $r=9/(5B)$. The value $B=3$ uses
the entire projection bound on this pair alone. Otherwise $r\le3/10$,
$s\ge9/20$ and $T_D\ge18$ by the preceding bounds. The same inequality
with $r,s$ interchanged applies. Thus $T_H=3$ and $r=1/B$.
If $B\ge4$, then $s\ge1/2$ again exhausts the bound.

If $B=2$, then $H=5+\sqrt5$. Write its character as
$(a_i+b_i\sqrt5)/2$. Orthogonality and the two codegrees give
$\sum a_i^2=10$, $\sum b_i^2=2$ and $\sum a_i b_i=2$.
The two nonzero $b_i$ are opposite signs by Perron orthogonality
and $a_i=b_i$ there. Indeed these two $a_i$ are odd and the unit
already contributes four. Thus the two corresponding dimensions
agree, and the remaining nonunit entries are a sign and zero.
Pairing with $d$ forces an invertible.

At $B=3$, $HH'=45$, $r=1/3$. We may assume $f=4$.
Indeed $f\ge6$ gives $s\ge1/2$, and at $f=5$ we have $225\mid N$
since $H$ and $5$ divide $D$. Then $\Delta^2\ge(7/15)^2-4/225=1/5$.
For $f=4$ we have $s=5/12$, $720\mid N$ and $D\ge sN/2\ge150$.
By Lemma~\ref{lem:coprime} the $H$-pair contributes $r$ to the
character expansion of the unit coefficient of $\nu$.
The rational four-row contributes $b/4$ with $b$ even and
$2(b/4)^2\le1$ by Lemma~\ref{lem:constant}. Hence $Q\ge1/6$,
contradicting \eqref{eq:q5rot} since
\[
 4\sqrt{(5/12)^2-4/720}+1/6-2\sqrt{5/150}>3/\sqrt5 .
\]

\subsection{Three rational codegrees}
Sort them as $f\le g\le h$. Set $\ell=\operatorname{lcm}(f,g,h)$
and let $e$ be the product of the absolute discriminants of the
complementary character fields, counting each orbit once. We have
\begin{equation}\label{eq:qtest}
 \ell^2\mid N,\qquad s=1-1/f-1/g-1/h,\qquad
 s^2\le 1/c+\min(s/c,4/\ell^2),\qquad
 Nfgh/(ce)\ \text{is a square}.
\end{equation}
Indeed all three divide $D$, and we use \eqref{eq:qstart} and
Lemma~\ref{lem:projection}. Thus each prime occurring to odd power
in $fgh/e$ divides $c$.

There is no cubic orbit. Its common codegree would be at most six
by $cs^2\le1+s$. By Lemma~\ref{lem:index} the discriminant of a
cyclic cubic field would divide its cube. The only possible conductor
supported at $2,3,5$ is nine, and $81$ divides none of these cubes.
By Lemmas~\ref{lem:smallrows} and~\ref{lem:three-block}
we have $f\ge4$. Any four-row is rational and occurs only
once. Hence $s\ge7/20$ and $c=5,8$.

The inequalities
\[
 (1-3/f)^2\le1/5+4/f^2,\quad
 (1-1/f-2/g)^2\le1/5+4/g^2,\quad
 (1-1/f-1/g-1/h)^2\le1/5+4/h^2
\]
give successively $f\le6$, $g\le8$, $h\le12$.
The following table uses just the bound on $s^2$ in \eqref{eq:qtest}
and then the requirement that every prime of odd valuation in $fgh/e$
divide $c$. For the middle column, take the least possible $c$
in the given range and the actual least common multiple.
The last column lists $(h,c)$.
\[
\begin{array}{@{}cccl@{}}
\toprule f&g&h& (h,c)\ \text{after the prime test}\\\midrule
4&5&5,\ldots,10&(5,5),(9,5)\\
4&6&6,7&(6,5)\\
4&8&8&(8,5)\\
5&5&5,6&(5,5),(5,8)\\
6&6&6&\text{none}\\
\bottomrule
\end{array}
\]
To check $e$, a rational five-row consists entirely of signs, by
Perron orthogonality. Two are never orthogonal in odd length.
Repeated fives therefore include a conjugate pair of discriminant
five. Repeated sixes are rational by Lemma~\ref{lem:smallrows}.
The only other repetition is a pair of eights, for which $e$ can
involve only two.

For $(4,6,6)$ at $c=5$ each rational six-row has conductor
exponent one at three. Its unique partner orbit cannot be
one of the two dimension rows, since Frobenius exchanges
them, and the four-row is isolated. Thus the six-rows agree
modulo three. Their squared distance is twelve, which is
not divisible by nine.

A rational nine-row has all nonunit entries even, since their
squares sum to eight. Evaluation of $XX^*$ for a nonunit $X$
modulo two then contradicts its unit coefficient. For $(4,8,8)$
we have $c=5$, $s=1/2$ and $64\mid N$ by \eqref{eq:qtest}.
Lemma~\ref{lem:projection} gives
$1/4-4/N=\Delta^2\le1/5$ by \eqref{eq:qstart}, hence $N\le80$.
Thus $N=64$, whereas \eqref{eq:qstart} requires $5\mid sN=32$.

\paragraph{The pair of fives.}
Put $\varphi=(1+\sqrt5)/2$. The conjugate five-rows can be written,
up to permutation and sign changes of the nonunit columns, as
\[
 (1,\varphi,\varphi',1,0),\qquad (1,\varphi',\varphi,1,0).
\]
Indeed, in doubled coordinates $a_i+b_i\sqrt5$ one has
$\sum a_i^2=10$, $\sum b_i^2=2$, $\sum a_i b_i=0$. A rational
five-row perpendicular to both would have equal signs in the two
irrational positions and a sum of three signs equal to zero.
This excludes $(5,5,5)$.

In $(4,5,5)$, orthogonality forces the four-row to be
$(1,-1,-1,0,1)$ after fixing the last sign. The dimension row in these signed
coordinates is therefore $(1,w,w,-1-w,2w-1)$. Write $J=w+w'$.
Orthogonality to its conjugate gives $7ww'=J-3$, so that
\[
 D=3+7w^2-2w=(6-J)+(7J-2)w .
\]
Both $D/4$ and $D/5$ are integral linear combinations of dimensions,
so $D/20\in\Z+\Z w$. Hence $J\equiv6\bmod20$ and
$J\equiv3\bmod7$, or $J\equiv66\bmod140$.
It follows that $D\ge 2w^2\ge2\cdot33^2$ by Perron domination.

Finally the two five-rows contribute $2/5$ to the unit coefficient
of $\nu$ by Lemma~\ref{lem:coprime}. As before the four-row
contributes at most $1/2$, so $Q\ge1/10$ and $Q-2y>0$.
But $s=7/20$ and $N\ge400$ imply $4\Delta\ge3/\sqrt5$,
contrary to \eqref{eq:q5rot}. This proves Proposition~\ref{prop:perfect-q}.

 \section{The cubic field}\label{sec:cubic}
Assume $G=\{\one\}$ and $[K:\Q]=3$. Then $D>17$ by
Lemma~\ref{lem:generator}. The two rows outside the
dimension orbit have integral codegrees $r\le t$. Indeed they take
values in fields of degree at most two and the codegrees lie in $K$.
Write $c$ for the conductor of $K$,
\[
 A=\Tr_K D,\quad N=N_K(D),\quad
 s=1-1/r-1/t=\Tr_K(1/D),\quad \ell=\operatorname{lcm}(r,t).
\]
Our aim is to recover the character table. We first bound $N$
using the two rotations, then exploit the divisibility
\begin{equation}\label{eq:cdiv}
                 \operatorname{lcm}(\ell^3,c^2)\mid N.
\end{equation}
Here $\ell$ divides $D$ by induction, and $\disc K=c^2$ divides
$N$ by Lemma~\ref{lem:index}. The conductor is a product of distinct
primes $1\bmod 3$ and possibly $9$, by the local characters of
order three. In particular $c\ge7$.

\subsection{The smallest row}
By Lemmas~\ref{lem:smallrows} and~\ref{lem:three-block}, $r\ge4$
and $(r,t)\ne(4,4)$. At $(4,5)$ the two rows are rational.
At five Lemma~\ref{li:conductor} isolates the four-row,
so all three dimension rows
must be in the block of the five-row. Indeed their entries in
the corresponding $S$-column are $1/5$, and any block outside
that of the five-row must sum to zero by Lemma~\ref{lem:blocks}.
But five is unramified in $K$, giving three inertia orbits
instead of the unique partner required by
Lemma~\ref{li:conductor}. At $(4,6)$ the six-row has conductor exponent one at two and
no partner since two is unramified and $4$ divides $D$.

At $(6,6)$ both rows are rational by Lemma~\ref{lem:smallrows},
since no real quadratic discriminant at most six divides twelve.
They have different reductions at three by their squared distance
of twelve, so Lemma~\ref{li:conductor} requires a different
partner orbit for each. If three
ramifies, the three dimension rows form only one inertia orbit.
Otherwise a partner forces $v_3(D)=1$. All five rows then have
conductor exponent one, impossible as they would form pairs.

\subsection{A norm estimate}
Put $y=d(\nu)/D$, $Q=\Tr_K y$ and let $\eta$ be a faithful
character of $\Gal(K/\Q)$. For $c=7,9,13,19$, reduction of two
modulo $c$ gives $\eta(2)$ a primitive cube root, so
$2H_\eta(2,1)=2\sqrt{3/c}$. At $c\ge21$ use
$2H_\eta(2,1)\le6/\sqrt c$. Thus Lemmas~\ref{li:constant}
and~\ref{lem:rotation} give
\begin{equation}\label{eq:cH}
 4s-1\le 2s+Q\le 2\sqrt{3/7}+9/D+6/\sqrt D
\end{equation}
by Fourier inversion and $d(\nu)\le1+2\sqrt{D-1}$.
If $r,t$ are both odd then $Q=s$ by Lemma~\ref{lem:coprime}.
At $(4,7)$ parity and the odd-codegree formula in
Lemmas~\ref{lem:constant} and~\ref{lem:coprime} give
$Q\in6/7+\frac12\Z$, hence $Q\ge5/14$ by Lemma~\ref{li:constant}.
Consequently $s\ge3/5$ and $2s+Q\ge3/2$ in all cases.
Indeed $s\ge5/8$ except at $(4,7)$ and $(5,5)$.

For the three reciprocals $x=1/D,x',x''$ we have
$s^2-3A/N=|\widehat x|^2\le1/7$ and
$x'x''=A/N-x(s-x)$. If $s\ge a\ge3/5$ put $L=(a^2-1/7)/3$.
Then $x'x''\ge L-a/D$ since $s^2/3-s/D$ increases in $s$.
Thus for $D<H$,
\begin{equation}\label{eq:cN}
           N\le D^2/(LD-a)<H^2/(LH-a)
\end{equation}
since $2a/L<17<D$. Here are the only bounds needed.
In each row the right side of \eqref{eq:cH} at $D=H$ is below
the indicated lower bound on $2s+Q$, and \eqref{eq:cN} then
gives the last column.
\[
\begin{array}{cccc}
\toprule
a&2s+Q\text{ at least}&H&N\text{ below}\\\midrule
3/5&3/2&1100&16000\\
3/5&5/3&340&5000\\
5/7&15/7&73&650\\
\bottomrule
\end{array}
\]

\subsection{Using the divisibility}
If $s<2/3$, only $r=4$, $7\le t\le11$ or $r=5$, $5\le t\le7$
remain. Except at $(5,5)$, either $\ell\ge28$ or $\ell=8,20$
is coprime to $c$. Both contradict $N<16000$ by \eqref{eq:cdiv}.

Thus $2s+Q\ge5/3$ by \eqref{eq:cH}, also true at $(5,5)$ since
$Q=s$ there. Hence $N<5000$ and $5\le\ell\le17$.
We need a common prime divisor of $c,\ell$ since
$49\cdot5^3>5000$. The possible common primes are three, seven
and thirteen. At $\ell=12,15$ the conductor must be divisible
by nine, giving $N\ge3\ell^3>5000$. The case $\ell=6$
would force the excluded $(6,6)$. Therefore $\ell=7,9,13,14$.
For odd $\ell$ here we have $r=t=\ell$, giving $2s+Q=3s\ge15/7$.
At fourteen we have $s\ge11/14$, so the same bound holds.
The last line gives $N<650$. Thus $\ell=c=7$ and $N=343$.

It follows that $A\ge42$ by the projection bound and $7\mid A$
since $A/D$ is integral. For the upper bound write $D',D''$
for the other conjugates. From $1/D'+1/D''=s-1/D$ we get
\[
 A-\tfrac{s^2N}4=D-\tfrac{(sD-2)^2}{4D}\,D'D''
                <4/s
\]
using $D'D''>4/s^2$. This leaves $42,49$.
At $49$ the discriminant of $z^3-Az^2+245z-343$ is negative.
Thus
\begin{equation}\label{eq:cpoly}
                 D^3-42D^2+245D-343=0,\qquad 35<D<36.
\end{equation}

\subsection{Reconstruction over the real seventh cyclotomic field}
At seven the dimension orbit is tame of size three with
$v_7(D)=1$, hence has conductor exponent one. By
Lemma~\ref{li:conductor} its partner
must consist of both remaining rows, since each remaining
orbit is tame of size at most two and also has exponent one. A real quadratic field would have
discriminant at most seven dividing fourteen, impossible. Write the nonunit
simples as $X,X^*,Y,Z$ with the last two self-dual.
By Lemma~\ref{lem:smallrows} one complementary row in this order is
\[
 \big(1,(k_0+\sqrt{-7})/2,(k_0-\sqrt{-7})/2,u,v\big),
 \qquad 2+2u^2+2v^2+k_0^2=7 .
\]
Hence $|u|=|v|=|k_0|=1$.
Put $\theta_i=2\cos(2\pi i/7)$ for $1\le i\le3$, $w=1+\theta_1$.
Then $w$ is a unit and $D=7w^2$ by \eqref{eq:cpoly}
and $\theta_i^3+\theta_i^2-2\theta_i-1=0$.
Column orthogonality gives
\[
 \Tr_K((d_X/w)^2)=3,\qquad
 \Tr_K((d_Y/w)^2)=\Tr_K((d_Z/w)^2)=5 .
\]
The product identity $\theta_i\theta_j=\theta_{i+j}+\theta_{i-j}$,
with $\theta_0=2$ and indices modulo seven up to sign, gives
$\Tr_K(\theta_i\theta_j)=7\delta_{ij}-2$. Its determinant
is $7^2=\disc K$, so the three $\theta_i$ form an integral basis.
In these coordinates the trace of the square of a vector $(b_i)$ is
$\sum_i b_i^2+2\sum_{i<j}(b_i-b_j)^2$.
A nonconstant integral vector has norm at least five,
with equality only at a signed coordinate vector.
Thus $d_X=w$, and $d_Y,d_Z$ are distinct, since the trace of
their scaled product is $-2uv$. As $-w\theta_2=1$, positivity
and noninvertibility leave, up to exchange,
\[
 d_Y=w\theta_1,\qquad d_Z=-w\theta_3 .
\]
Orthogonality to $d$ gives $u=-1,v=1,k_0=-1$ using
$\sum\theta_i=-1$. This determines every character and so all products.

In $\Ad(\mathrm{SU}(3)_4)$ the weights for $X,X^*,Y,Z$ are
$(3,0),(0,3),(2,2),(1,1)$. The quantum Weyl formula gives exactly
these dimensions. Equivalently, with $P$ the fundamental
representation, multiplication by $P$ adds $(1,0),(-1,1),(0,-1)$
to the label, dropping weights outside the level-four alcove
\cite{AndersenParadowski}. Thus $Z=PP^*-\one$ and
$X=P^3-2PP^*+\one$. The resulting rules are
\[
\begin{array}{ll}
 X^2=X^*+Y, & XX^*=\one+Z,\\
 XY=X^*+Z,& XZ=X+Y+Z,\\
 Y^2=\one+Y+Z,& YZ=X+X^*+Y+Z,\\
 Z^2=\one+X+X^*+Y+2Z.&
\end{array}
\]
They give the required unitary realization with maximum multiplicity two.

 \section{The two largest dimension fields}\label{sec:five-high}
Use the positive spherical conjugate and let $B\subset\cO_K$ be
the order generated by the simple dimensions, with
$h=[\cO_K:B]$, $\Delta=\disc K$ and $N=\mathrm N_{K/\Q}(D)$.
In degrees four and five all simples are self-dual. Indeed the
conjugates of $d$ are real, and the only possible remaining
character is rational.

\subsection{The quartic exclusion}
\begin{proposition}\label{prop:five-quartic}
In degree four, a category with only the unit invertible satisfies
$D\le17$.
\end{proposition}
\begin{proof}
Assume $D>17$. Write $\rho$ for the rational row and $f$ for its codegree.
The order inside $B\times\Z$ is given by a congruence
\[
 (b,n)\in K_0(\cC)\quad\Longleftrightarrow\quad
 n\equiv\phi(b)\pmod f
\]
for a unital map $\phi:B\to\Z/f$. In fact the intersection with
the rational axis is $f\Z$ by the primitive idempotent of $\rho$,
whose unit coefficient is $1/f$ and whose other entries are
$\rho(X)/f$. Comparing regular discriminants (Lemma~\ref{lem:index})
and using integrality of $D/f$ gives
\begin{equation}\label{eq:five-quartic-order}
 fN=f^2\Delta h^2,\qquad f^3\mid\Delta h^2 .
\end{equation}

Suppose an odd prime $p$ divides $f$ exactly once. At $p$ the
rational row has conductor exponent one. By Lemma~\ref{li:conductor},
a dimension orbit under inertia also has exponent one. The ramification is tame
and all conjugates of $D$ have the same valuation, so every
inertia orbit has exponent one. They occur in pairs. Thus
$1+4/e$ is even for the ramification index $e$, forcing $e=4$.
In particular $K$ is cyclic and $p\equiv1\bmod4$ by abelianity.

\emph{Two rotations.}
Set $z=\sum_X\nu_2(X)X$, $y=xd(z)$, $s=\Tr_K x=1-1/f$,
$Q=\Tr_K y=1-\rho(z)/f$ by character inversion.
By Lemma~\ref{lem:constant}, $\rho(z)\equiv f\bmod2$.
By Lemma~\ref{li:constant},
\[
 1\ge Q\ge 2|s-4/5|+3/5.
\]
By Lemmas~\ref{lem:smallrows} and~\ref{lem:three-block},
$f\ge4$. The prime restriction excludes $6,7$. At $f=4$ the bounds
and parity give $\rho(z)=0$. At $f=5$ Lemma~\ref{lem:coprime}
gives $\rho(z)=1$. For $f\ge8$ use $Q\ge2s-1$.

Let $H=\sum_{\eta\ne1}H_\eta(2,1)$ over the three nontrivial
field characters. Fourier inversion at $2x+y$, Lemma~\ref{lem:rotation}
and $y\le x+2\sqrt x$ give
\begin{equation}\label{eq:five-two-rot}
 2s+Q\le H+12/D+8/\sqrt D.
\end{equation}
The conductor estimates we need are
\[
\begin{array}{lcc}
 & H\text{ at most}&\Delta\text{ at least}\\ \hline
 K=\Q(\zeta_{15})^+ &2.05&1125\\
 \text{all other fields}&1.92&1600 .
\end{array}
\]
Here $\Delta$ is the product of the three conductors
\cite{Washington}. A quadratic character of conductor $a$
contributes $2/\sqrt a$, increased to $3/\sqrt a$ if
$a\equiv1\bmod8$.
In the biquadratic case the largest two possible contributions
at distinct conductors above seventeen are $3/\sqrt{33},3/\sqrt{41}$.
If all conductors are at least twelve the sum is at most
$3/\sqrt{17}+2/\sqrt{12}+2/\sqrt{13}$.
Otherwise the pairs of smallest conductors still to check are
\[
 (5,8),(5,12),(5,13),(5,17),(8,12),(8,13),(8,17).
\]
Their third conductors are respectively $40,60,65,85,24,104,136$,
giving both estimates.

In the cyclic case the conductors are $a,b,b$ with $a\mid b$
and $b\ge15$, since $15$ is the first modulus with an even
character of order four. Note that $a=5$ requires $b=15$ or
$b\ge20$. At even $b$ the faithful contributions
are each $2/\sqrt b$ and $b\ge16$. At odd $b$ and
$a\equiv5\bmod8$ the faithful character takes $\pm i$ at two,
giving $H=2/\sqrt a+2\sqrt{5/b}$. At $a\equiv1\bmod8$ use $H\le3/\sqrt a+6/\sqrt b$,
where $a\ge17$. At $a=b=17$ the faithful character takes $-1$
at two, giving $H=7/\sqrt{17}$. These formulas give the table.

\emph{The norm.}
For $g\ne1$ we have $|2(x+g(x))-s|\le r=56/125$.
Indeed at an involution the left side is the modulus of the Fourier
coefficient at the quadratic character trivial on $g$. At an element
of order four it is bounded by $\sqrt2$ times the modulus at a
faithful character. Use Lemma~\ref{lem:projection} and
$\max(1/\sqrt5,\sqrt{2/15})<r$. Thus the other three reciprocals
are at least $(s-r)/2-x>0$. For fixed sum the product is least
when two take this lower bound. Consequently
\begin{equation}\label{eq:five-four-endpoints}
 N^{-1}\ge x\big((s-r)/2-x\big)^2(r+x).
\end{equation}
Here are strict upper bounds for $(D,N)$. Entries $s_0,L_0$
are lower bounds for $s,2s+Q$.
\[
\begin{array}{c|cc|rr|rr}
 & & &\multicolumn{2}{c|}{H\le2.05}&
 \multicolumn{2}{c}{H\le1.92}\\
 f&s_0&L_0&D&N&D&N\\\hline
 4&3/4&5/2&370&38000&230&24000\\
 5&4/5&12/5&590&44000&326&25000\\
 \ge8&7/8&5/2&370&19000&230&12000
\end{array}
\]
To check any pair $(A,M)$ in the table, the right side of
\eqref{eq:five-two-rot} at $D=A$ and the indicated bound on $H$
is below $L_0$. The right side of \eqref{eq:five-four-endpoints}
at $s=s_0$ exceeds $1/M$ at $x=1/A,1/17$, hence throughout
the interval by logarithmic concavity.

\emph{The remaining congruence.}
For $\Delta\ge1600$ the last columns give $N<4f\Delta$,
hence $h=1$. At conductor fifteen the first columns give $h\le2$.
Then $f$ is odd by \eqref{eq:five-quartic-order}. Since two is
unramified and $D$ is a $d$-number, $4\mid v_2(N)$, again giving
$h=1$. For $f\ge8$ the last row gives $f^4\le N<19000$,
so $f\le11$. The value ten would force even conductor
by \eqref{eq:five-quartic-order}, hence $N\ge10\cdot1600$,
contrary to the last column.

Now $f^3\mid\Delta$ and $\phi$ is defined on $\cO_K$.
If $p^2\mid f$, the induced map to $\Z/p^2$ factors locally
through one completion above $p$, since the target has no
nontrivial idempotents. There $p$ is a unit times a
uniformizer to a power at least two since $p$ ramifies.
The uniformizer must map into $(p)$, an impossibility.
Thus $f$ is squarefree. By the prime restriction this leaves
$f=5$ and $K$ cyclic, totally ramified at five. Its quadratic conductor $a$ is divisible by five
and $a^3\le\Delta=N/5<8800$. Thus $a=5$ and the quadratic
subfield is $F=\Q(\sqrt5)$.

Put $w=\Tr_{K/F}x$. Character inversion gives
$\Tr_K(5xB)\subset\Z$, so $5w$ is in the codifferent of $F$.
It is integral also at five, since the integral $D/5$ has norm
prime to five by \eqref{eq:five-quartic-order} and $v_5(\Delta)=3$.
Thus $5w$ is an algebraic integer of trace four, say
$(4+m\sqrt5)/2$ with $m$ even. The conductor-five estimate gives
$|w-w'|\le1/\sqrt5$, forcing $m=0$.
The real part of a faithful Fourier coefficient is therefore
$2x-2/5$. Its modulus is greater than $2/5-2/17>1/\sqrt{15}$,
a contradiction.
\end{proof}

\subsection{The sole quintic ring}
\begin{proposition}\label{prop:five-quintic}
In degree five the based ring is that of the even subcategory
of $\mathrm{SU}(2)_9$.
\end{proposition}
\begin{proof}
By the quintic descent argument,
$K=\Q(\zeta_{11})^+$, $N=11^4h^2$ is odd,
$\Tr_K x=1$ and $\Tr_K(x^2)\le3/11$. In particular
Lemma~\ref{lem:coprime} gives a conjugate $v\ne x$ with
\[
 v=x\sum_X\nu_2(X)d_X\le x+2\sqrt x .
\]
Indeed the automorphism $\zeta_{11}\mapsto\zeta_{11}^6$ acts
nontrivially on $K$.

For any two distinct reciprocal conjugates $u,v$, Cauchy's
inequality gives
\[
 u^2+v^2+(1-u-v)^2/3\le3/11.
\]
The left side decreases in each coordinate on $[0,1/8]^2$
and exceeds the bound at $(1,41)/400$ and $(1,1)/20$.
Thus $x>1/400$ by the estimate on $v$, and the second
smallest reciprocal exceeds $1/20$. The third exceeds $1/10$,
since $3(1/10)^2+(7/10)^2/2>3/11$ by Cauchy's inequality
on the first three and last two entries. Move the excess of
the four smallest entries over these lower bounds to the
largest, decreasing the product. This gives
\[
 N < 400\cdot20\cdot10^2\big/(1-1/400-1/20-2/10)<11^6 .
\]
Thus $h<11$. For each prime $p\ne11$ the $d$-number property
gives $5\mid v_p(N)=2v_p(h)$ since $p$ is unramified.
It follows that $B=\cO_K$.

Write $b_j=\zeta_{11}^j+\zeta_{11}^{-j}$ for $1\le j\le5$.
As in Section~\ref{sec:cubic}, the product formula gives
$\Tr_K(b_i b_j)=11\delta_{ij}-2$. The determinant is
$11^4=\disc K$, so the $b_j$ form an integral basis.
The recursion $b_{j+1}=b_1 b_j-b_{j-1}$ with $b_0=2$
gives $\cO_K=\Z[b_1]$, and $\sum b_j=-1$.
Writing $11x=-\sum t_j b_j$ gives
\[
 \sum t_j=11,\qquad
 t_j=2-\Tr_K(x b_j)\in\Z,\qquad
 \sum t_j^2=11(2+\Tr_K(x^2))\le25.
\]
Integrality uses the unit coefficient on $B$. The minimum square
sum at sum eleven is $25$, attained only at permutations of
$(2,2,2,2,3)$. The least reciprocal is $x$, so $x=(2-b_1)/11$.

The even subcategory of $\mathrm{SU}(2)_9$ has precisely this
reciprocal dimension and its label $8$ has dimension $-b_5$,
generating $\cO_K$. Both simple bases are therefore orthonormal
integral bases for the same form $\Tr_K(xuv)$ on $\cO_K$.
Such bases differ by signed permutations and positivity fixes
the signs. This identifies the two rings.
\end{proof}
 \section{Sharp bounds and conclusion}\label{sec:end}
There are nine integral rings and two further weakly integral
rings (Section~\ref{sec:models}). Among the remaining six, four
have nontrivial invertibles (Sections~\ref{sec:small}
and~\ref{sec:action}). For $G=1$, Proposition~\ref{prop:perfect-q}
rules out quadratic fields, Section~\ref{sec:cubic} gives one cubic
ring, and Lemma~\ref{lem:generator} with
Propositions~\ref{prop:five-quartic} and~\ref{prop:five-quintic}
leaves one quintic ring. Thus $|G|=1,2,3,4,5$ gives $3,7,1,5,1$
rings respectively. For fixed $|G|$ the dimension $D$, group
structure and duality separate the rows of Table~\ref{tab:five}.

The finite group models use their standard unitary structures.
For $A_5$ the two characters of degree three, denoted $U,V$,
and those of degrees four and five, denoted $W,Z$, give
\[
\begin{array}{ll}
 U^2=\one+U+Z,\quad UV=W+Z,& UW=V+W+Z,\quad UZ=U+V+W+Z,\\
 W^2=\one+U+V+W+Z,& WZ=U+V+W+2Z,\\
 Z^2=\one+U+V+2W+2Z.&
\end{array}
\]
Here $U,V$ can be exchanged. Thus this ring has maximum
multiplicity two. The other maxima follow from the displayed
products, the near-group rule and the level-$k$ rule for
$\SU(2)_k$. For the quintic ring $D=11/(4\sin^2(\pi/11))<35$
by $\sin t\ge t-t^3/6$ at $t=\pi/11$. Equation~\eqref{eq:cpoly}
bounds the other irrational perfect example. Comparing the rows now
gives $\mu\le4$ and $D\le48+24\sqrt3$, with the stated equality
cases. This proves Theorem~\ref{thm:five}.

\subsection*{Recognition by one integer}
Put $W_j=\sum_U U^j$ over the simple classes. Since $W_2$ is self-dual,
$M_{2,4}=[W_2W_4:\one]=\sum_{U,V}\dim\operatorname{Hom}(U^2,V^4)$.
We give this dot product in the order of Table~\ref{tab:five},
expanding paired rows, with the number $a=[W_2:\one]$ of self-dual
simples and $b=\dim\operatorname{End}(W_1^2)$ for comparison.
\[
\begin{array}{c|rrrrrrrrr}
 &1&2&3&4&5&6&7&8&9\\ \hline
 a&1&3&5&3&3&5&1&5&3\\
 b&125&164&164&221&244&244&317&259&259\\
 M_{2,4}&5&44&52&269&556&564&165&83&75\\[3pt]
 &10&11&12&13&14&15&16&17\\ \cline{1-9}
 a&5&5&3&5&5&5&3&5\\
 b&293&419&419&461&931&671&658&1093\\
 M_{2,4}&97&211&203&233&3539&363&390&1069
\end{array}
\]
Either $M_{2,4}$ alone or the pair $(a,b)$ identifies the ring.

Up to order, $(2,4)$ is the only separating product
of total degree at most six. On both Tambara--Yamagami
rows, with $P=\sum_{g\in G}g$ and remaining class $X$,
$W_{2j+1}=P+4^jX$, and $W_{2j}$ for $j>0$ acts on
$\langle P,X\rangle$ by $4+4^j$. Hence $X^2=P,\ PX=4X$
give the same answer for any product with an odd index.
Also $W_4=4+4P$. The remaining failures are
\[
\begin{array}{c|rrrr}
 &W_2&W_2^2&W_2^3&W_6\\\hline
 \text{Rows}&2,4&8,12&4,7&7,11\\
 \text{Common unit coefficient}&3&35&441&75 .
\end{array}
\]

 The \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/catalogues/rank5.json}{model tables} and \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank5/Rank5_Classification/verify.py}{optional exact checks} are on GitHub.

\section*{Acknowledgments}
The National Natural Science Foundation of China supported this work (Grant~12471031).

 \end{document}